\documentclass[12pt,reqno]{amsart}

\advance \topmargin by -\headheight
\advance \topmargin by -\headsep
\evensidemargin \oddsidemargin
\usepackage{amsmath,amsfonts,amssymb,amsthm}
\usepackage{mathtools,booktabs,url}
\usepackage{xcolor,tikz}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{sea}{RGB}{0,106,107}
\definecolor{brick}{RGB}{165,68,29}
\definecolor{deep}{RGB}{31,53,82}
\definecolor{soft}{RGB}{101,118,136}
\definecolor{amber}{RGB}{145,102,22}

\newcommand{\Hol}{\operatorname{Hol}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\Sone}{\mathbb S^1}
\newcommand{\Reg}{M^\circ}
\newcommand{\bx}{\bar\partial}
\newcommand{\Par}{\mathcal P}
\newcommand{\dA}{\mathrm{d}A}
\newcommand{\charact}{\mathbf 1}

\title[Holonomy and invariant functions on Euclidean cone surfaces]{Holonomy and invariant functions on Euclidean cone surfaces with an application to polygonal billiards}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\hypersetup{pdftitle={Holonomy and invariant functions on Euclidean cone surfaces with an application to polygonal billiards},pdfauthor={Xiyu Hu}}

\begin{document}

\begin{abstract}
This paper rewrites OpenAI's proof of ergodicity for irrational triangular billiards in the setting of Euclidean cone surfaces. Let $M$ be a compact connected oriented Euclidean cone surface without boundary, with finite singular set $V$. Write $U_t f=f\circ\Phi_t$ for the geodesic flow acting on $L^2$ of the regular unit tangent bundle with Liouville probability $\nu$. Every invariant function is locally parallel, and parallel transport gives the isometry
\[
 \{f \in L^2(\nu) : U_t f = f \text{ for every } t \in \mathbb R\}
 = \mathcal P \simeq L^2(\mathbb S^1, \mathrm d\sigma)^{\operatorname{Hol}(M\setminus V)},
\]
where $\mathcal P$ consists of functions depending locally only on direction, $\mathrm d\sigma=\mathrm d\theta/(2\pi)$, and $\operatorname{Hol}(M\setminus V)$ is the linear holonomy group. The flow is ergodic precisely when this group is dense in $SO(2)$. A finite group of order $q$ selects the Fourier indices $q\mathbb Z$.

The key cancellation occurs along angular Fourier modes of one parity. Summing in steps of two leaves the energy of a single mode. A cutoff on whole orbit segments and a long time average permit this calculation without assuming horizontal derivatives of the invariant function. We write the limiting argument as a pairing at two smoothing radii.

For the metric double of a bounded simple polygon, this description gives the billiard invariants as direction functions fixed by the side reflections. Ergodicity is equivalent to the presence of an angle irrational relative to $\pi$. The invariant projection also determines the strong $L^2$ limit of the angularly weighted two-point counting operators.
\end{abstract}

\maketitle

\section{Introduction}

\noindent\textbf{Scope of this rewrite.}
OpenAI proved ergodicity for every triangle with an irrational angle in~\cite{oai26a}. The present paper is an expository rewrite of that argument on a Euclidean cone surface. The author claims no essentially new idea or method of proof. The aim is to make the cancellation in the angular variable explicit and to follow the surviving coefficient through the regularization and the two limits.

Parallel transport along a regular geodesic preserves its velocity. A square-integrable function of direction at one point therefore defines a flow invariant if it is unchanged by transport around loops. The converse is less immediate. In a flat chart the equation $Xf=0$, with $X=\cos\theta\,\partial_{x_1}+\sin\theta\,\partial_{x_2}$, allows $f(x,\theta)=\psi(x\cdot(-\sin\theta,\cos\theta))$ for arbitrary $\psi\in L^2(\mathbb R)$. How can compactness and the geometry of the surface rule out this transverse dependence?

Let $M$ be a compact, connected, oriented Euclidean cone surface without boundary. Thus a finite singular set $V \subset M$ has complement $\Reg = M \setminus V$ equipped with a maximal atlas of flat charts whose transition maps are oriented Euclidean isometries, and each point of $V$ admits a punctured neighborhood isometric to the flat cone metric $\mathrm dr^2 + r^2\mathrm d\phi^2$ with $\phi \in \mathbb R/\beta\mathbb Z$ for some positive finite cone angle $0 < \beta < \infty$. In particular, cone angles strictly larger than $2\pi$ are permitted. Let $S\Reg$ denote the unit tangent bundle of $\Reg$, endowed with the normalized probability measures
\[
 \mathrm d\mu = \frac{\dA}{|M|},\qquad
 \mathrm d\sigma = \frac{\mathrm d\theta}{2\pi},\qquad
 \mathrm d\nu = \mathrm d\mu\,\mathrm d\sigma,
\]
where $\dA$ is flat area and $|M| = \int_M \dA$. As verified in Section~\ref{sec:flow}, the geodesic flow $\Phi_t$ is defined for all $t \in \mathbb R$ on a full-measure subset of $S\Reg$ and preserves $\nu$, generating a strongly continuous unitary group $U_t f = f \circ \Phi_t$ on $L^2(\nu)$.

Call a function $f \in L^2(\nu)$ \emph{parallel} if on every connected flat chart $U \subset \Reg$ it agrees $\nu$-almost everywhere with a function depending solely on the chart direction angle $\theta$. The subspace $\Par \subset L^2(\nu)$ of parallel functions is closed in $L^2(\nu)$: covering $\Reg$ by countably many flat disks, the space of direction-only functions on each disk is closed in $L^2$, and $\Par$ is their intersection. Fix an oriented orthonormal frame $\mathcal F_0$ at a base point $x_0 \in \Reg$, and let $\Hol(\Reg) \subset SO(2)$ be the linear holonomy group consisting of all rotations obtained by parallel transporting $\mathcal F_0$ around piecewise smooth loops in $\Reg$. The conclusion is that every invariant function is parallel.

\begin{theorem}[Holonomy rigidity]\label{thm:rigidity}
Let $M$ be a compact, connected, oriented Euclidean cone surface without boundary. Then
\begin{equation}\label{eq:classification}
 \{f \in L^2(\nu) : U_t f = f \text{ for every } t \in \mathbb R\}
 = \Par \simeq L^2(\Sone, \mathrm d\sigma)^{\Hol(\Reg)}.
\end{equation}
The identification on the right is isometric and is given by parallel extension from the base frame $\mathcal F_0$.
\end{theorem}

The classification in \eqref{eq:classification} immediately characterizes ergodicity and the angular Fourier spectrum of invariant functions on arbitrary compact cone surfaces.

\begin{corollary}[Ergodicity and finite-order holonomy]\label{cor:cone}
The geodesic flow $\Phi_t$ on $(S\Reg,\nu)$ is ergodic if and only if $\Hol(\Reg)$ is dense in $SO(2)$. If $\Hol(\Reg)$ is finite of order $q \ge 1$, then the allowed angular Fourier indices in \eqref{eq:classification} are precisely $q\mathbb Z$.
\end{corollary}

Passing to the metric double converts Theorem~\ref{thm:rigidity} and Corollary~\ref{cor:cone} into a complete description of the invariant space and ergodicity for polygonal billiards. Let $P \subset \mathbb R^2$ be a bounded simple polygon with nonempty interior (we write $P$ for its open interior as well). Let $H_P \subset O(2)$ be the subgroup generated by reflections across the lines through the origin parallel to the sides of $P$, and measure physical velocity direction $\theta \in \Sone$ in a single fixed Euclidean frame on the table.

\begin{corollary}[Polygonal billiards]\label{cor:polygon}
Consider unit-speed specular billiards in a bounded simple polygon $P$ with normalized Liouville probability measure $\mathrm d\mu_P = |P|^{-1}\,\mathrm dx\,\mathrm d\sigma$. The billiard-invariant functions in $L^2(\mu_P)$ are precisely
\[
 f(x,\theta) = F(\theta), \qquad F \in L^2(\Sone, \mathrm d\sigma)^{H_P}.
\]
The full billiard flow is ergodic if and only if at least one interior angle of $P$ is an irrational multiple of $\pi$. In particular, $P$ may be nonconvex and have reflex vertices.
\end{corollary}

As a further application developed in Section~\ref{sec:counts}, Corollary~\ref{cor:polygon} determines the strong $L^2$ operator limit of the angularly weighted two-point billiard counting kernel $K_R^m(x,y)$ integrated against any fixed spatial test function $\varphi \in L^2(P, \mathrm dx/|P|)$ (Corollary~\ref{cor:counts}), while also clarifying why invariant-space rigidity alone yields neither an $L^2(P\times P)$ kernel bound nor pointwise asymptotics for prescribed endpoints.

\medskip\noindent\textbf{Background.}
Polygonal billiards and flat-surface geodesic flows split sharply according to whether linear holonomy is finite or infinite. When every interior angle of $P$ is a rational multiple of $\pi$, the reflection group $H_P$ is finite and the classical unfolding of Fox and Kershner~\cite{fk36} and Zemlyakov and Katok~\cite{zk75} lifts the billiard to a directional flow on a compact translation surface (see the survey~\cite{mt02}). On compact translation surfaces, Teichm\"uller dynamics and the $\mathrm{SL}(2,\mathbb R)$ action on moduli spaces yield deep rigidity and quantitative results: Kerckhoff, Masur, and Smillie~\cite{kms86} proved unique ergodicity in almost every direction and deduced ergodicity for a dense $G_\delta$ set of polygons (strengthened explicitly by Vorobets~\cite{vor97}); Eskin and Masur~\cite{em01} proved quadratic counting asymptotics for generic flat surfaces; Chaika and Forni~\cite{cf26} established weak mixing for a dense $G_\delta$ set of polygons; and recent work of the author~\cite[Part~III]{hu26} obtained power-saving $L^2$ error bounds $O(R^{4-\eta_g})$ from a fixed regular source for point-to-point geodesic counting on compact translation surfaces of genus $g \ge 2$ and rational polygons.

Once linear holonomy is dense in $SO(2)$---in particular whenever a polygon has an irrational interior angle---the classical unfolding produces an infinite-sheeted noncompact surface, directional foliations fail to close up into compact flat submanifolds, and Teichm\"uller renormalization breaks down. Investigating the complementary analytic approach directly on compact cone surfaces, Forni and Moll~\cite[Sections~3--4]{fm25} developed the horizontal-angular Cauchy--Riemann calculus on $S\Reg$ and proved~\cite[Corollary~4.2]{fm25} that under non-rational holonomy any solution to $X_\theta v = 0$ lying in the horizontal Sobolev space $H^{1,0}$ must be constant along the holonomy foliation. Yet an immediate analytic barrier separates such PDE results from Theorem~\ref{thm:rigidity}: a general invariant function $f \in L^2(\nu)$ carries \emph{no a priori horizontal Sobolev regularity}. Because $X$ acts only along the direction $\theta$, $Xf = 0$ prevents oscillation along trajectories while permitting arbitrary $L^2$ roughness in the transverse coordinate.

\medskip\noindent\textbf{The orbit cutoff.}
The difficulty is already present on the double of a triangle. OpenAI's construction~\cite[Sections~3--5]{oai26a} leaves room for spatial smoothing by retaining whole orbit segments that stay clear of the cone points. Put $r(x)=d_M(x,V)$, marking a regular point of angle $2\pi$ if $V$ is empty. This changes neither the flow up to null sets nor the linear holonomy group. A disk of radius $O(\eps)$ about a cone point has area $O(\eps^2)$. Sampling a segment of length $T$ at intervals of length $\eps$ therefore bounds the measure of segments approaching within $L\eps$ of $V$ by $O(T\eps+\eps^2)$.

Take $T_\eps=s/\eps$ with $0<\eps<s<1$. This is the longest time scale for which the bound keeps the discarded measure of order $s$. Translating the averaging interval gives a difference of two endpoint values divided by $T_\eps$. The indicator of the retained set is never differentiated. Consequently the average $g_\eps$ is supported where $r\ge L\eps$ and $\|Xg_\eps\|_2=O_s(\eps)$ for fixed $f$. Smoothing at radius $\eps$ gives $w_\eps=S_\eps g_\eps$ with $\|\nabla w_\eps\|_2=O(\eps^{-1})$. The gain from the long average pays for one derivative.

\medskip\noindent\textbf{Why one Fourier mode remains.}
The algebraic core is the cancellation in OpenAI's coefficient estimate~\cite[Lemma~3]{oai26a}, using the horizontal calculus of Forni and Moll~\cite{fm25}. At time frequency zero the indices $m,m+2,m+4,\ldots$ form a single chain. Each interior energy occurs twice with opposite signs. The energy at $m$ occurs only once. This is why the argument controls a fixed coefficient before any summability of the gradients of the invariant function is known. For the role of both parities at nonzero frequency see~\cite{oai26b}.

Here is the same calculation in bilinear form. In an oriented flat chart $z=x_1+ix_2$ put $\partial=\frac12(\partial_{x_1}-i\partial_{x_2})$ and $\bx=\frac12(\partial_{x_1}+i\partial_{x_2})$. The $j$-th angular coefficient $w_j$ is a section of a flat unitary line bundle. In $(Xw)_{j+1}=\partial w_j+\bx w_{j+2}$, reverse the sign of the second term to form $(L_mw)_{j+1}$ for $j=m,m+2,\ldots$, and set the other output coefficients to zero. For $u,v\in L^2(\nu)$ with compact spatial support in $\Reg$ and square-integrable horizontal first derivatives, Lemma~\ref{lem:energy} gives
\begin{equation}\label{eq:intro-bilinear}
 \frac12\ip{\nabla u_m}{\nabla v_m}
 = \ip{Xu}{L_m v} + \ip{L_m u}{Xv}.
\end{equation}
Setting $u=v=w_\eps$ gives $\|\nabla(w_\eps)_m\|_2^2\le 4\|Xw_\eps\|_2\|\nabla w_\eps\|_2$. This bounds the gradient of each fixed mode uniformly in $\eps$. It allows us to take a weak limit of that gradient. It does not yet show that the limit vanishes.

\medskip\noindent\textbf{The order of limits.}
On the triangular double OpenAI tests a Fourier tail and applies the coefficient estimate again to an intermediate limit~\cite[Proposition~5]{oai26a}. We organize this part of the proof by pairing two spatial smoothing radii. The following proposition records what is needed from the orbit averages.

\begin{proposition}[Weak limits at the transport scale]\label{prop:compact}
For a sufficiently large constant $L = L(M)$, suppose that along a sequence $\eps \downarrow 0$ one has
\begin{equation}\label{eq:criterion}
 \supp g_\eps \subset \{r \ge L\eps\},\qquad
 \norm{g_\eps}_2 \le A,\qquad
 \norm{Xg_\eps}_2 \le B\eps,
\end{equation}
where $A,B$ are fixed constants and $Xg_\eps$ is understood distributionally on $S\Reg$. Then every weak $L^2(\nu)$ limit of $\{g_\eps\}$ belongs to $\Par$.
\end{proposition}

To prove Proposition~\ref{prop:compact}, we insert a fine regularization $u = w_\eps = S_\eps g_\eps$ and a fixed coarse regularization $v = w_\delta = S_\delta g_\delta$ ($\eps \ll \delta$ along the same weak-convergent subsequence) into \eqref{eq:intro-bilinear}, where $S_\delta$ denotes flat convolution at radius $\delta$ outside a cutoff zone $\{r \le K\delta\}$ for a geometric constant $K = K(M) < L - 5$. The first right-hand term $\ip{Xw_\eps}{L_m w_\delta}$ is $O(\eps/\delta)$ and vanishes as $\eps \downarrow 0$. In the second term $\ip{L_m w_\eps}{Xw_\delta} = \ip{L_m w_\eps}{S_\delta Xg_\delta}$, naive Cauchy--Schwarz would produce $O(\delta/\eps)$. However, because $\supp g_\delta \subset \{r \ge L\delta\}$ gives $\supp(Xg_\delta) \subset \{r \ge L\delta\}$, the support margin keeps every contributing pair of points away from the cutoff boundary of $S_\delta$ in both directions of integration (Lemma~\ref{lem:transfer}). Thus $S_\delta$ transfers cleanly across the inner product and commutes with $L_m$ on $\{r \ge L\delta\}$:
\[
 \ip{L_m w_\eps}{S_\delta Xg_\delta} = \ip{L_m S_\delta w_\eps}{Xg_\delta}_{\{r \ge L\delta\}}.
\]
For fixed $\delta > 0$, $u \mapsto \ip{L_m S_\delta u}{Xg_\delta}_{\{r \ge L\delta\}}$ is bounded on $L^2(\nu)$ with norm $O(\delta^{-1}\|Xg_\delta\|_2) = O(B)$. Sending $\eps \downarrow 0$ first passes $w_\eps \rightharpoonup w$ across the pairing to yield
\[
 \left|\ip{\nabla w_m}{\nabla(w_\delta)_m}\right|
 \le 2B\,\delta \norm{\nabla S_\delta w}_{L^2(r > K\delta)}.
\]
Now the field $w$ on the right is fixed, independent of $\delta$. Sending $\delta \downarrow 0$ along the same subsequence drives the right-hand side to zero by strong convergence of $\delta \nabla S_\delta$ on fixed $L^2$ inputs, while the left-hand side tends to $\norm{\nabla w_m}_2^2$, forcing $\nabla w_m = 0$ for every $m \in \mathbb Z$.

\medskip\noindent\textbf{Scope and structural obstructions.}
Four features delimit the reach of this method. First, the quadratic cone-tip area bound $|\{r < c\eps\}| \le C_c\eps^2$ is critical for the time-mesh estimate $\nu(G_\eps^c) \le C(2 + T_\eps/\eps)\eps^2$ at $T_\eps = s/\eps$ (Remark~\ref{rem:restrictions}). Second, flatness enters essentially in both the Stokes pairing underlying \eqref{eq:intro-bilinear} and the exact commutation $S_\delta L_m = L_m S_\delta$, so curved metrics introduce uncontrolled connection and curvature terms. Third, as shown by the high-frequency plane-wave example in Proposition~\ref{prop:failure}, the scaled gradient $\delta\nabla S_\delta$ does not converge to zero in operator norm; passing to the fixed weak limit $w$ before taking $\delta \downarrow 0$ is therefore structurally forced and yields no quantitative convergence rate. Fourth, Theorem~\ref{thm:rigidity} characterizes time-frequency zero only; it neither excludes nonzero eigenvalues $U_t f = e^{i\lambda t}f$ (weak mixing) nor produces pointwise two-point counting asymptotics.

\medskip\noindent\textbf{Organization of the paper.}
Section~\ref{sec:flow} constructs the full-measure regular geodesic flow and proves the bilinear angular energy identity \eqref{eq:intro-bilinear}. Section~\ref{sec:regularization} builds the embedded flat disks away from $V$ and establishes the $L^2$ and gradient properties of the local smoothing operator $S_\eps$. Section~\ref{sec:two-scale} proves the interior convolution transfer lemma, deduces Proposition~\ref{prop:compact}, and demonstrates the failure of uniform operator-norm decay. Section~\ref{sec:identification} applies Proposition~\ref{prop:compact} to orbit-segment averages to prove Theorem~\ref{thm:rigidity} and Corollary~\ref{cor:cone}, and records the geometric limitations of the argument. Section~\ref{sec:polygon} deduces Corollary~\ref{cor:polygon} via the metric double, and Section~\ref{sec:counts} establishes the spatially averaged two-point counting asymptotic (Corollary~\ref{cor:counts}). Throughout, complex inner products $\ip{\cdot}{\cdot}$ are linear in the first slot and conjugate-linear in the second, $\norm{\cdot}_2$ denotes the $L^2$ norm with respect to $\nu$ (or $\mu$ on base sections, as indicated), and $C$ denotes a positive constant depending at most on $M$ and the choice of smoothing kernel, which may change from line to line.

\medskip\noindent\textbf{Acknowledgments.}
The author is grateful to Bing Xu for his seminar, in which the author first learned of related problems and the underlying background material.

\medskip\noindent\textbf{AI Statement.}
The proof follows OpenAI's argument for triangular billiards~\cite{oai26a}. The author makes no claim to a new method. AI systems generated the mathematical exposition and calculations in this manuscript. GPT-6.3 produced the initial argument and draft during an investigation of the error term in geodesic counting on flat surfaces in Part~III of the author's earlier preprint~\cite{hu26}. Gemini~4~Neon reorganized and edited the exposition. The author has checked and understood parts of the argument and has not independently verified the proof in full. The author takes responsibility for this submission.

\section{Regular geodesic flow and the angular energy identity}\label{sec:flow}

To work directly with $L^2(\nu)$ invariants without imposing smoothness assumptions, we first verify that the geodesic flow is well defined on a full-measure subset of $S\Reg$ and identify its distributional generator $X$ in local flat charts. We then decompose $L^2(\nu)$ into angular Fourier modes and establish the bilinear energy identity \eqref{eq:intro-bilinear} that governs all subsequent estimates.

\subsection{Full-measure geodesic flow on the regular bundle}\label{subsec:flow}

Since $M$ is a connected topological surface and $V$ is finite, the regular locus $\Reg = M \setminus V$ is connected. If $V = \varnothing$ (so $M$ is a flat torus), we mark one ordinary point $p_0 \in M$ of cone angle $\beta = 2\pi$ and include it in $V$; excluding trajectories hitting $p_0$ removes a null set and leaves the measure-theoretic flow unchanged, while a small loop around an angle-$2\pi$ point carries trivial linear holonomy, so $\Hol(\Reg)$ is unchanged as well. We may therefore assume throughout that $V \ne \varnothing$.

Because $M$ is compact with its flat cone length metric, $M$ is complete and serves as the metric completion of $\Reg$. Suppose a unit-speed regular geodesic $\gamma(t)$ cannot be continued past a finite time $T > 0$ inside $\Reg$. Since $\gamma$ is $1$-Lipschitz, $\lim_{t \uparrow T} \gamma(t) = p$ exists in $M$, and necessarily $p \in V$ (otherwise $\gamma$ would extend straight across a flat chart around $p$). Fix a punctured cone neighborhood $U_p = \{x \in \Reg : 0 < d_M(x,p) < r_p\}$ isometric to $\{(r,\phi) : 0 < r < r_p,\ \phi \in \mathbb R/\beta_p\mathbb Z\}$ with metric $\mathrm dr^2 + r^2\mathrm d\phi^2$. Lifting the final subsegment of $\gamma$ to the universal cover $(0,r_p) \times \mathbb R$ and developing into $\mathbb R^2 \setminus \{0\}$ via $(r,\tilde\phi) \mapsto (r\cos\tilde\phi, r\sin\tilde\phi)$ maps $\gamma$ to a Euclidean straight line segment terminating at the origin $0 \in \mathbb R^2$. Consequently, the final segment approaching $p$ is a radial ray with constant angle $\phi \in \mathbb R/\beta_p\mathbb Z$.

Reversing time from $p$, every initial state $z \in S\Reg$ whose forward geodesic hits $p \in V$ in finite time is uniquely determined by the incoming radial direction $\phi \in \mathbb R/\beta_p\mathbb Z$ at $p$ and the elapsed time $t > 0$ along the reversed ray (see Figure~\ref{fig:clearance}(a)). Choose a countable cover of $\Reg$ by flat coordinate disks. For each $p \in V$, any compact nonsingular subsegment joining a small circle $\{d_M(\cdot,p) = r_p/2\}$ back to $z$ can be traced through finitely many flat disks of this countable cover; there are only countably many such finite disk chains. On each parameter patch in $(\mathbb R/\beta_p\mathbb Z) \times \mathbb R_{>0}$, the reversed geodesic map is smooth in $(\phi,t)$ and takes values in the $3$-dimensional manifold $S\Reg$, so its image has zero $3$-dimensional Liouville measure. Taking the countable union over all $p \in V$, all disk chains, and both forward and backward times shows that the set $\Omega \subset S\Reg$ of states with complete regular trajectories for all $t \in \mathbb R$ satisfies $\nu(S\Reg \setminus \Omega) = 0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
 \begin{scope}[shift={(0,0)}]
   \draw[rounded corners=5pt,fill=white,draw=soft!35] (-0.2,-0.65) rectangle (7.15,4.15);
   \node[deep,font=\footnotesize\bfseries] at (3.47,3.82) {(a) Cone neighborhood and flat disks};

   \coordinate (P) at (1.25,1.72);
   \def\Rsec{3.00}
   \fill[brick!14] (P) -- ($(P)+(24:1.12)$) arc[start angle=24,end angle=-36,radius=1.12] -- cycle;
   \fill[sea!6] ($(P)+(24:1.12)$) -- ($(P)+(24:\Rsec)$) arc[start angle=24,end angle=-36,radius=\Rsec] -- ($(P)+(-36:1.12)$) arc[start angle=-36,end angle=24,radius=1.12] -- cycle;

   \draw[deep,thick] (P) -- ($(P)+(24:\Rsec)$);
   \draw[deep,thick] (P) -- ($(P)+(-36:\Rsec)$);
   \draw[amber,dashed] ($(P)+(24:0.74)$) arc[start angle=24,end angle=-36,radius=0.74];
   \draw[brick,dashed,thick] ($(P)+(24:1.12)$) arc[start angle=24,end angle=-36,radius=1.12];

   \draw[brick,thick,->] ($(P)+(-12:2.55)$) -- ($(P)+(-12:0.12)$);
   \node[brick,font=\scriptsize] at (2.82,0.88) {radial hit};

   \coordinate (X) at (5.30,2.22);
   \fill[sea!12] (X) circle (0.94);
   \draw[sea,dashed,thick] (X) circle (0.94);
   \fill[sea!28] (X) circle (0.31);
   \draw[sea,thick] (X) circle (0.31);
   \fill[deep] (X) circle (0.055) node[above right,font=\scriptsize,inner sep=1.5pt] {$x$};
   \node[sea,font=\scriptsize] at (5.30,3.38) {$B(x,4\eps)$};
   \node[deep,font=\scriptsize] at (5.30,1.62) {$B(x,\eps)$};

   \fill[brick] (P) circle (0.065) node[left=2pt,deep,font=\scriptsize] {$p\in V$};
   \node[deep,font=\scriptsize] at (0.76,0.48) {angle $\beta$};
   \node[amber,font=\scriptsize] at (2.18,2.40) {$K\eps$};
   \node[brick,font=\scriptsize] at (2.68,2.14) {$L\eps$};
   \node[deep,font=\scriptsize] at (3.47,-0.32) {hitting rays: $2$-dim.\ patches in $S\Reg$};
 \end{scope}

 \begin{scope}[shift={(7.55,0)}]
   \draw[rounded corners=5pt,fill=white,draw=soft!35] (-0.15,-0.65) rectangle (7.20,4.15);
   \node[deep,font=\footnotesize\bfseries] at (3.52,3.82) {(b) Trajectory clearance mesh ($\le\eps$)};

   \fill[brick!10] (0.95,0.52) rectangle (6.65,1.48);
   \fill[amber!10] (0.95,1.48) rectangle (6.65,1.98);
   \draw[deep,->,thick] (0.95,0.52) -- (6.85,0.52) node[right,font=\scriptsize] {$t$};
   \draw[deep,->,thick] (0.95,0.52) -- (0.95,3.18) node[above,font=\scriptsize] {$r(\Phi_t z)$};

   \draw[brick,dashed,thick] (0.95,1.48) -- (6.65,1.48);
   \node[brick,left,font=\scriptsize] at (0.92,1.48) {$L\eps$};
   \draw[amber,dashed] (0.95,1.98) -- (6.65,1.98);
   \node[amber,left,font=\scriptsize,inner sep=1.5pt] at (0.92,1.98) {$(L{+}1)\eps$};

   \foreach \x/\lbl in {1.75/t_1,2.65/t_2,3.55/t_k,4.45/t_{k+1},5.35/t_{k+2},6.25/T_\eps}{
     \draw[soft,dotted] (\x,0.52) -- (\x,3.02);
     \draw[deep] (\x,0.46) -- (\x,0.58);
     \node[deep,below,font=\scriptsize] at (\x,0.44) {$\lbl$};
   }
   \node[deep,below,font=\scriptsize] at (0.95,0.44) {$0$};
   \draw[sea,<->] (2.65,2.88) -- (3.55,2.88) node[midway,above,font=\scriptsize] {$\le\eps$};

   \draw[sea,very thick] (0.95,2.65) .. controls (1.55,2.85) and (2.20,2.28) .. (2.65,2.38)
     .. controls (3.10,2.48) and (3.32,1.95) .. (3.55,1.76)
     .. controls (3.82,1.40) and (4.05,1.06) .. (4.28,1.28)
     .. controls (4.48,1.54) and (4.92,2.38) .. (5.35,2.52)
     .. controls (5.80,2.66) and (6.12,2.40) .. (6.25,2.50);

   \fill[brick] (4.08,1.14) circle (0.06);
   \fill[amber!85!black] (3.55,1.76) circle (0.06);
   \draw[deep,dotted] (4.08,1.14) -- (4.08,0.52);
   \node[deep,font=\scriptsize] at (3.65,-0.32) {$1$-Lipschitz $\Rightarrow$ dip forces $r(\Phi_{t_k}z)<(L{+}1)\eps$};
 \end{scope}
\end{tikzpicture}
\caption{Geometric setup near the cone set $V$. Left: away from $\{r \le K\eps\}$, points with $r(x)\ge L\eps$ carry nested embedded flat disks $B(x,\eps)\subset B(x,4\eps)$, while trajectories hitting $p\in V$ terminate radially. Right: along a trajectory of length $T_\eps=s/\eps$, any excursion below $L\eps$ is trapped at a mesh point inside $\{r<(L+1)\eps\}$.}\label{fig:clearance}
\end{figure}

In flat charts, $\Phi_t$ acts locally by straight-line translation preserving both flat area and direction, so $\Phi_t$ preserves $\nu$ on $\Omega$. The Koopman operators $U_t f = f \circ \Phi_t$ therefore form a unitary group on $L^2(\nu)$. Strong continuity $U_t f \to f$ as $t \to 0$ holds first for $f \in C_c(S\Reg)$ (whose support stays at positive distance from $V$ for small $|t|$) and extends to all $f \in L^2(\nu)$ by density and unitarity. For $\psi \in C_c^\infty(S\Reg)$, the support of $\psi$ and all its translates over sufficiently short times remain in a compact subset of $\Reg$, so $\lim_{t \to 0} t^{-1}(U_t \psi - \psi) = X\psi$ in $L^2(\nu)$, where $X$ is computed in local flat coordinates. For general $u, h \in L^2(\nu)$, we interpret $Xu = h$ distributionally on $S\Reg$ via
\[
 \ip{h}{\psi} = -\ip{u}{X\psi} \qquad \text{for every } \psi \in C_c^\infty(S\Reg),
\]
using the convention that complex inner products are linear in the first argument and conjugate-linear in the second.

\subsection{Flat unitary line bundles and the bilinear angular energy identity}\label{subsec:energy}

We write the cancellation in~\cite[Lemma~3]{oai26a} with two test fields. Using two fields lets us smooth them at different radii in Section~\ref{sec:two-scale}.

In an oriented flat chart $z = x_1 + i x_2$ on $\Reg$, define the Cauchy--Riemann operators and geodesic vector field
\[
 \partial = \tfrac12(\partial_{x_1} - i\partial_{x_2}),\qquad
 \bx = \tfrac12(\partial_{x_1} + i\partial_{x_2}),\qquad
 X = e^{i\theta}\partial + e^{-i\theta}\bx = \cos\theta\,\partial_{x_1} + \sin\theta\,\partial_{x_2}.
\]
Write $\nabla = (\partial_{x_1}, \partial_{x_2})$ for the horizontal spatial gradient taken with the tangent direction held parallel-transported (constant $\theta$ in the flat chart). For a function $w \in L^2(\nu)$, define its angular Fourier coefficients in the chart by
\[
 w_j(x) = \int_{\Sone} w(x,\theta) e^{-ij\theta}\,\frac{\mathrm d\theta}{2\pi}, \qquad j \in \mathbb Z.
\]
Under an oriented flat transition map $z' = e^{i\varphi} z + c$ (where $\varphi \in \mathbb R/2\pi\mathbb Z$ is locally constant), tangent angles transform by $\theta' = \theta + \varphi$ and the Cauchy--Riemann operators by $\partial' = e^{-i\varphi}\partial$ and $\bx' = e^{i\varphi}\bx$. Consequently, the transformed Fourier coefficient satisfies
\[
 w'_j(z') = \int_{\Sone} w(z,\theta) e^{-ij(\theta+\varphi)}\,\frac{\mathrm d\theta}{2\pi} = e^{-ij\varphi} w_j(z),
\]
so $w_j$ is a global section of the flat unitary line bundle $E_j$ associated with the $j$-th power of the holonomy character. In particular, $|\nabla w_j|^2 = |\partial_{x_1} w_j|^2 + |\partial_{x_2} w_j|^2$ is globally well defined pointwise, and Parseval's identity in $\theta$ gives $\sum_{j\in\mathbb Z}\norm{\nabla w_j}_{L^2(\mu)}^2 = \norm{\nabla w}_{L^2(\nu)}^2$ whenever $w$ has locally square-integrable horizontal first derivatives.

Moreover, $\partial w_j$ and $\bx w_{j+2}$ both carry the transition factor $e^{-i(j+1)\varphi}$ under chart changes, making both sides of
\begin{equation}\label{eq:transport-mode}
 (Xw)_{j+1} = \partial w_j + \bx w_{j+2}
\end{equation}
globally well-defined sections of $E_{j+1}$ whenever $\nabla w$ is locally in $L^2$. To isolate a single angular mode energy, fix any integer $m \in \mathbb Z$ (positive, zero, or negative) and define the operator $L_m$ by reversing the sign of $\bx w_{j+2}$ on the parity chain starting at $m$:
\begin{equation}\label{eq:Lm}
 (L_m w)_{j+1} = \partial w_j - \bx w_{j+2}, \qquad j = m, m+2, m+4, \ldots,
\end{equation}
setting $(L_m w)_k = 0$ for all other output indices $k \in \mathbb Z$. Using $|a-b|^2 \le 2(|a|^2 + |b|^2)$ and the pointwise identity $2(|\partial u|^2 + |\bx u|^2) = |\nabla u|^2$, Parseval's identity yields
\begin{equation}\label{eq:Lm-bound}
 \norm{L_m w}_{L^2(E \times \Sone)} \le \norm{\nabla w}_{L^2(E \times \Sone)}
\end{equation}
for every measurable spatial subset $E \subset \Reg$, with constant $1$ independent of $m$ and $E$.

\begin{lemma}[Bilinear angular energy identity]\label{lem:energy}
Suppose $u, v \in L^2(\nu)$ have compact spatial support in $\Reg$ and square-integrable horizontal first derivatives $\nabla u, \nabla v \in L^2(\nu)$. Then, for every $m \in \mathbb Z$,
\begin{equation}\label{eq:bilinear}
 \frac12\ip{\nabla u_m}{\nabla v_m}
 = \ip{Xu}{L_m v} + \ip{L_m u}{Xv}.
\end{equation}
The inner product on the left is taken in $L^2(\Reg,\mathrm d\mu)$ (for sections of $T^*\Reg\otimes E_m$), and those on the right in $L^2(S\Reg,\mathrm d\nu)$.
\end{lemma}

\begin{proof}
Consider first $u, v \in C_c^\infty(S\Reg)$. In any oriented flat chart, a direct calculation gives
\[
 \partial u_j\,\overline{\partial v_j} + \bx u_j\,\overline{\bx v_j}
 = \frac12\,\nabla u_j\cdot\overline{\nabla v_j},
 \qquad
 \partial u_j\,\overline{\partial v_j} - \bx u_j\,\overline{\bx v_j}
 = \frac{i}{2}\bigl(\partial_{x_1}u_j\,\overline{\partial_{x_2}v_j} - \partial_{x_2}u_j\,\overline{\partial_{x_1}v_j}\bigr),
\]
so the difference integrates to $\frac{i}{2|M|}\int_{\Reg} \mathrm d(u_j\,\mathrm d\overline{v_j})$. Because the transition factors $e^{-ij\varphi}$ and $e^{ij\varphi}$ are locally constant and inverse to each other on chart overlaps, the $1$-form $u_j\,\mathrm d\overline{v_j}$ is globally defined and compactly supported inside the boundaryless manifold $\Reg$. By Stokes' theorem its exterior derivative integrates to zero, giving
\begin{equation}\label{eq:stokes}
 \ip{\partial u_j}{\partial v_j}
 = \ip{\bx u_j}{\bx v_j}
 = \frac14\ip{\nabla u_j}{\nabla v_j}.
\end{equation}
For general $u, v \in L^2(\nu)$ with compact spatial support $K \subset \Reg$ and $\nabla u, \nabla v \in L^2(\nu)$, cover $K$ by finitely many flat coordinate disks compactly contained in $\Reg$, apply a smooth spatial partition of unity, and mollify in $(x,\theta)$ on each chart. This yields $u^{(n)}, v^{(n)} \in C_c^\infty(S\Reg)$ supported over a common compact subset of $\Reg$ such that $u^{(n)} \to u$, $v^{(n)} \to v$ and $\nabla u^{(n)} \to \nabla u$, $\nabla v^{(n)} \to \nabla v$ in $L^2(\nu)$. Since Fourier projection contracts $L^2$, \eqref{eq:stokes} extends to all $u,v$ in the stated class.

Now apply Parseval's identity in $\theta$ to the right-hand side of \eqref{eq:bilinear}. By \eqref{eq:transport-mode} and \eqref{eq:Lm}, only output modes $j+1$ with $j \in m + 2\mathbb Z_{\ge 0}$ contribute, and mode $j+1$ contributes
\begin{align*}
 &\ip{\partial u_j + \bx u_{j+2}}{\partial v_j - \bx v_{j+2}}
 + \ip{\partial u_j - \bx u_{j+2}}{\partial v_j + \bx v_{j+2}}\\
 &\qquad = 2\ip{\partial u_j}{\partial v_j} - 2\ip{\bx u_{j+2}}{\bx v_{j+2}}\\
 &\qquad = \frac12\bigl(\ip{\nabla u_j}{\nabla v_j} - \ip{\nabla u_{j+2}}{\nabla v_{j+2}}\bigr),
\end{align*}
where the cross terms cancel identically and the last step uses \eqref{eq:stokes}. Summing over $j = m, m+2, \ldots, m+2N$ telescopes to $\frac12\ip{\nabla u_m}{\nabla v_m} - \frac12\ip{\nabla u_{m+2N+2}}{\nabla v_{m+2N+2}}$ (Figure~\ref{fig:chain}). Since $\sum_{k\in\mathbb Z} \norm{\nabla u_k}_2^2 = \norm{\nabla u}_2^2 < \infty$ and similarly for $v$, Cauchy--Schwarz forces the terminal term to tend to zero as $N \to \infty$, proving \eqref{eq:bilinear}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,every node/.style={font=\small}]
 \foreach \a/\b in {0/m,3/{m+2},6/{m+4},9/{m+6}}{
   \node[deep] at (\a,0) {$E_{\b}$};
 }
 \foreach \a/\b in {0/{m+1},3/{m+3},6/{m+5}}{
   \node[deep] at (\a+1.5,1.48) {$\b$};
   \draw[sea,very thick,->] (\a+1.23,1.26) -- (\a+0.24,0.30)
         node[midway,above left,inner sep=1pt] {$+$};
   \draw[brick,very thick,->] (\a+1.77,1.26) -- (\a+2.76,0.30)
         node[midway,above right,inner sep=1pt] {$-$};
 }
 \draw[sea,very thick] (-.38,-.27)--(.38,-.27);
 \foreach \a in {3,6}{\draw[soft,thin] (\a-.52,-.19)--(\a+.52,.19);}
 \draw[sea,dashed,thick,->] (10.18,1.10) -- (9.24,.30);
 \node[deep] at (10.45,1.36) {$\cdots$};
 \node[font=\footnotesize,anchor=east,deep] at (-.70,1.48) {output mode $(j{+}1)$};
 \node[font=\footnotesize,anchor=east,deep] at (-.70,0) {energy $E_j = \tfrac12\ip{\nabla u_j}{\nabla v_j}$};
\end{tikzpicture}
\caption{The cancellation in Lemma~\ref{lem:energy}, following~\cite[Lemma~3]{oai26a}. Output mode $j+1$ contributes $E_j-E_{j+2}$. The interior energies cancel in pairs. As $N\to\infty$, the upper endpoint $E_{m+2N+2}$ tends to zero, leaving only $E_m$.}\label{fig:chain}
\end{figure}

In particular, setting $u = v = w$ in \eqref{eq:bilinear} and applying \eqref{eq:Lm-bound} yields the single-scale angular energy estimate
\begin{equation}\label{eq:one-energy}
 \norm{\nabla w_m}_2^2 \le 4\norm{Xw}_2\norm{\nabla w}_2.
\end{equation}
For $\norm{Xw}_2=O(\eps)$ and $\norm{\nabla w}_2=O(\eps^{-1})$, this controls each fixed coefficient. In Section~\ref{sec:two-scale} we return to \eqref{eq:bilinear} with different smoothing radii to see why the limiting gradient vanishes.

\section{Local flat smoothing away from the cone points}\label{sec:regularization}

We follow the local smoothing construction of~\cite[Section~3]{oai26a}. Recall that $r(x)=d_M(x,V)$, with the same notation for its pullback to $S\Reg$, and that $V\ne\varnothing$.

Around each cone point $p_i \in V$, choose a radius $r_i > 0$ so small that the punctured metric disk $\{0 < d_M(x,p_i) < r_i\}$ is isometric to the flat Euclidean cone sector $\{(r,\phi) : 0 < r < r_i,\ \phi \in \mathbb R/\beta_i\mathbb Z\}$ with $0 < \beta_i < \infty$, and choose $r_0 > 0$ smaller than $\frac12\min_i r_i$ (and also smaller than $\frac14\min_{i\ne j} d_M(p_i,p_j)$ if $|V|\ge 2$).
\begin{itemize}
\item On the model infinite cone $C_{\beta_i} = \{(r,\phi) : r > 0,\ \phi \in \mathbb R/\beta_i\mathbb Z\}$, rotational symmetry and compactness of the circle $\{r = 1\}$ provide $c_i \in (0, 1/32)$ such that $\exp_{(1,\phi)}$ maps the Euclidean disk of radius $16c_i$ isometrically into $C_{\beta_i} \setminus \{0\}$. By cone scaling, any point $x$ with $0 < r(x) < r_0$ admits an embedded flat coordinate disk of radius $16c_i r(x)$.
\item On the compact regular region $\{x \in M : r(x) \ge r_0\}$, compactness provides a uniform radius $\eta_0 > 0$ such that every point admits an embedded flat coordinate disk of radius $16\eta_0$.
\end{itemize}
In either case, shrinking an embedded flat coordinate disk of radius $4\rho$ by a factor of four guarantees that any curve in $M$ joining two points of the inner disk (at Euclidean distance $< 2\rho$) and leaving the larger disk must travel from distance $< \rho$ to distance $4\rho$, costing length $> 3\rho > 2\rho$. Consequently, the inner disk is literally the intrinsic metric ball $B(x,\rho)$ equipped with Euclidean normal coordinates, and every shortest path between two of its points remains inside it. Fixing
\[
 K > 1 + \max_i c_i^{-1},
\]
every point $x \in \Reg$ with $r(x) > (K-1)\eps$ admits an embedded flat metric ball $B(x,4\eps)$ for all sufficiently small $\eps > 0$ (specifically $4\eps < \min(4\eta_0, r_0/K)$). Notice the $+1$ margin in $K$: if $r(x) > K\eps$ and $d_M(x,y) \le \eps$, then $r(y) > (K-1)\eps$, so both $x$ and $y$ possess embedded flat metric balls of radius $4\eps$ containing the connecting segment. Moreover, summing the sector areas $\frac12\beta_i(c\eps)^2$ for $c\eps < r_0$ (and bounding by $|M| \le (|M|/r_0^2)(c\eps)^2$ for $c\eps \ge r_0$) gives, for every fixed $c > 0$,
\begin{equation}\label{eq:tip-area}
 |\{x \in M : r(x) < c\eps\}| \le C_c \eps^2,
\end{equation}
regardless of whether any cone angle $\beta_i$ exceeds $2\pi$.

Fix a smooth, nonnegative, radial kernel $\rho \in C_c^\infty(\mathbb R^2)$ supported in the unit disk $\{|z| < 1\}$ with $\int_{\mathbb R^2}\rho(z)\,\mathrm dz = 1$, and set $\rho_\eps(z) = \eps^{-2}\rho(z/\eps)$. For $x \in \Reg$ with $r(x) > K\eps$, define $S_\eps F(x,v)$ by spatial convolution in $B(x,\eps)$ with parallel transport $\tau_{xy}$ along the unique shortest segment from $x$ to $y$ in $B(x,4\eps)$:
\[
 S_\eps F(x,v) = \int_{B(x,\eps)} \rho_\eps(\exp_x^{-1} y)\,F(y,\tau_{xy}v)\,\dA(y),
\]
and set $S_\eps F(x,v) = 0$ for $r(x) \le K\eps$. Spatial derivatives of a general output $S_\eps F$ will always be taken inside the safe open set $\{r > K\eps\}$.

\begin{lemma}[Local smoothing]\label{lem:smoothing}
For all sufficiently small $\eps > 0$, the operators $S_\eps$ satisfy
\begin{equation}\label{eq:smoothing-bound}
 \norm{S_\eps F}_2 \le \norm{F}_2,\qquad
 \eps\norm{\nabla S_\eps F}_{L^2(r > K\eps)} \le C\norm{F}_2 \qquad (F \in L^2(\nu)).
\end{equation}
For each fixed $F \in L^2(\nu)$,
\begin{equation}\label{eq:strong-smoothing}
 S_\eps F \longrightarrow F \text{ in } L^2(\nu),\qquad
 \eps\norm{\nabla S_\eps F}_{L^2(r > K\eps)} \longrightarrow 0
 \qquad (\eps \downarrow 0).
\end{equation}
Fix $L > K + 5$. If $F \in L^2(\nu)$ satisfies $\supp F \subset \{r \ge L\eps\}$, then $S_\eps F$ vanishes identically on $\{r < (L-1)\eps\}$ (in particular in a neighborhood of the cutoff boundary $\{r = K\eps\}$), has compact spatial support in $\Reg$, and satisfies $\nabla S_\eps F \in L^2(\nu)$ globally. If, in addition, $XF \in L^2(\nu)$ distributionally on $S\Reg$, then $XS_\eps F = S_\eps XF$.
\end{lemma}

\begin{proof}
For $r(x) > K\eps$ and $x' \in B(x,\eps)$, we have $B(x',\eps) \subset B(x,2\eps) \subset B(x,4\eps)$. In the flat coordinates of $B(x,4\eps)$, parallel transport $\tau_{x'y}$ is constant in angle, so $S_\eps F$ reduces to Euclidean convolution with $\rho_\eps$ at fixed $\theta$. Since $\rho_\eps(\exp_x^{-1} y)\,\dA(y)$ is a probability measure on $B(x,\eps)$ and $\tau_{xy}$ preserves $\mathrm d\sigma$, Cauchy--Schwarz in $y$ followed by integration in $\theta$ and $\mathrm d\mu(x) = \dA(x)/|M|$ yields
\[
 \norm{S_\eps F}_2^2
 \le \int_{M^\circ}\left(\int_{\{r(x)>K\eps\}} \rho_\eps(\exp_x^{-1}y)\,\dA(x)\right)
 \left(\int_{\Sone}|F(y,w)|^2\,\mathrm d\sigma(w)\right)\frac{\dA(y)}{|M|}
 \le \norm{F}_2^2,
\]
because whenever $r(x) > K\eps$ and $d_M(x,y) \le \eps$ we have $r(y) > (K-1)\eps$, so $B(y,\eps)$ is an embedded flat disk and the inner integral in $x$ is at most $\int_{\mathbb R^2}\rho_\eps = 1$. Differentiating under the integral sign at $x$ gives
\[
 \eps\nabla S_\eps F(x,\theta) = \int_{B(x,\eps)} \eps^{-2}(\nabla\rho)\!\left(\frac{\exp_x^{-1}y}{\eps}\right) F(y,\tau_{xy}\theta)\,\dA(y),
\]
whose spatial kernel has $L^1$ norm at most $\int_{\mathbb R^2}|\nabla\rho|$ in either variable $x$ or $y$ (using the same flat disk around $y$); Schur's test in space together with $L^2(\Sone)$ integration in $\theta$ proves the second inequality in \eqref{eq:smoothing-bound}.

If $F \in C_c^\infty(S\Reg)$, then for $\eps$ sufficiently small the $\eps$-neighborhood of $\supp F$ stays inside $\{r > K\eps\}$, so $S_\eps F$ agrees globally with smooth flat-chart convolution: $S_\eps F \to F$ uniformly (hence in $L^2$), and $\norm{\nabla S_\eps F}_2 \le \norm{\nabla F}_2$ remains bounded, making $\eps\norm{\nabla S_\eps F}_{L^2(r>K\eps)} \to 0$. Density of $C_c^\infty(S\Reg)$ in $L^2(\nu)$ combined with the uniform bounds \eqref{eq:smoothing-bound} establishes \eqref{eq:strong-smoothing} for all $F \in L^2(\nu)$.

Suppose now that $\supp F \subset \{r \ge L\eps\}$ with $L > K+5$. If $r(x) < (L-1)\eps$, then every $y \in B(x,\eps)$ satisfies $r(y) < L\eps$, where $F$ vanishes a.e., so $S_\eps F$ vanishes on $\{r < (L-1)\eps\}$. Since $\{r < (L-1)\eps\}$ and $\{r > K\eps\}$ are open sets covering $\Reg$, \eqref{eq:smoothing-bound} gives global square-integrable horizontal derivatives $\nabla S_\eps F \in L^2(\nu)$, and $\supp(S_\eps F) \subset \{r \ge (L-1)\eps\}$ is compact in $\Reg$.

Finally, assume also $XF \in L^2(\nu)$ distributionally. Let $\psi \in C_c^\infty(S\Reg)$. In the pairing $\ip{S_\eps h}{\psi}$ for any $h \in L^2(\nu)$ supported in $\{r \ge L\eps\}$, every contributing pair $(x,y)$ satisfies $r(y) \ge L\eps$ and $d_M(x,y) \le \eps$, hence $r(x) \ge (L-1)\eps > (K+4)\eps > K\eps$. Both $x$ and $y$ lie strictly inside the safe region where the cutoff of $S_\eps$ is inactive, and reversing the connecting segment inverts parallel transport ($\tau_{yx} = \tau_{xy}^{-1}$) while preserving $\mathrm d\sigma$ and $\rho_\eps$; hence $\ip{S_\eps h}{\psi} = \ip{h}{S_\eps\psi}_{\{r\ge L\eps\}}$. Applying this with $h = XF$ (which satisfies $\supp(XF) \subset \supp F \subset \{r \ge L\eps\}$ by locality) and choosing $\chi \in C_c^\infty(\{r > (L-1)\eps\})$ equal to $1$ on a neighborhood of $\{r \ge L\eps\}$ gives
\[
 \ip{S_\eps XF}{\psi}
 = \ip{XF}{\chi S_\eps\psi}
 = -\ip{F}{X(\chi S_\eps\psi)}
 = -\ip{F}{X(S_\eps\psi)}_{\{r\ge L\eps\}}.
\]
On $\{r \ge L\eps\}$, $S_\eps$ acts in local flat coordinates by Euclidean convolution with $\theta$ constant, so $X(S_\eps\psi) = S_\eps(X\psi)$ smoothly there. Applying the same symmetry to $h = F$ gives $-\ip{F}{S_\eps(X\psi)}_{\{r\ge L\eps\}} = -\ip{S_\eps F}{X\psi}$, proving $XS_\eps F = S_\eps XF$ distributionally (and hence in $L^2(\nu)$).
\end{proof}

\section{Two-scale convolution transfer and weak limits}\label{sec:two-scale}

We now write the limiting argument described in the introduction using two copies of the regularized field in \eqref{eq:bilinear}. Fix $K$ and $L>K+5$ as in Lemma~\ref{lem:smoothing}, and for any small radius $\delta>0$ write
\[
 D_\delta = \{x \in \Reg : r(x) > K\delta\}, \qquad
 A_\delta = \{x \in \Reg : r(x) \ge L\delta\}.
\]
Restricted bundle inner products and norms such as $\ip{\cdot}{\cdot}_{A_\delta}$ and $\norm{\cdot}_{L^2(D_\delta)}$ are taken over the inverse image of the indicated base set in $S\Reg$.

Even though the zero cutoff of $S_\delta$ on $\{r \le K\delta\}$ breaks global self-adjointness on $L^2(\nu)$, inputs supported in $A_\delta$ enjoy a margin of $(L-K)\delta > 5\delta$ from the cutoff boundary (Figure~\ref{fig:twoscale}(a)). This margin keeps both variables of integration well inside $D_\delta$ and permits us to move $S_\delta$ onto the left slot of the pairing, where it commutes with $L_m$.

\begin{lemma}[Transfer on the interior support]\label{lem:transfer}
Suppose $u, h \in L^2(\nu)$ satisfy $\nabla u \in L^2(\nu)$ and $\supp h \subset A_\delta$. Then
\begin{equation}\label{eq:transfer}
 \ip{L_m u}{S_\delta h} = \ip{L_m S_\delta u}{h}_{A_\delta}.
\end{equation}
Moreover, for each fixed $\delta > 0$, the right-hand side defines a bounded linear functional of $u \in L^2(\nu)$ with norm at most $C\delta^{-1}\norm{h}_2$.
\end{lemma}

\begin{proof}
If $x \in A_\delta$ and $d_M(x,y) \le \delta$, then the triangle inequality for $r$ gives $r(y) \ge (L-1)\delta > (K+4)\delta$, so both $x$ and $y$ and the entire connecting flat segment lie inside $D_\delta$, where the cutoff is inactive. The normal-coordinate descriptions from $x$ and from $y$ parametrize the same segment with opposite orientations, reversing parallel transport ($\tau_{yx} = \tau_{xy}^{-1}$) while preserving $\mathrm d\sigma$, the radial kernel $\rho_\delta$, and the area normalization $|M|^{-1}$. Interchanging $(x,v)$ and $(y,\tau_{xy}v)$ therefore gives
\[
 \ip{F}{S_\delta h} = \ip{S_\delta F}{h}_{A_\delta} \qquad (F \in L^2(\nu)).
\]
Apply this identity to $F = L_m u \in L^2(\nu)$. Around every $x \in A_\delta$, $B(x,4\delta) \subset D_\delta$ is a flat coordinate disk in which $S_\delta$ acts by spatial Euclidean convolution with angle held constant; consequently, $S_\delta$ commutes on a neighborhood of $A_\delta$ both with taking each angular Fourier mode and with weak horizontal derivatives $\partial, \bx$. Formula~\eqref{eq:Lm} therefore yields $S_\delta L_m u = L_m S_\delta u$ a.e.\ on $A_\delta$, proving \eqref{eq:transfer}. Finally, \eqref{eq:Lm-bound} and \eqref{eq:smoothing-bound} give
\[
 \left|\ip{L_m S_\delta u}{h}_{A_\delta}\right|
 \le \norm{L_m S_\delta u}_{L^2(A_\delta)} \norm{h}_2
 \le \norm{\nabla S_\delta u}_{L^2(D_\delta)} \norm{h}_2
 \le C\delta^{-1}\norm{u}_2\norm{h}_2. \qedhere
\]
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
 \begin{scope}[shift={(0,4.72)}]
  \draw[rounded corners=5pt,fill=white,draw=soft!35] (-0.2,-0.53) rectangle (14.6,1.88);
  \node[deep,font=\footnotesize\bfseries] at (7.2,1.59) {(a) Support margin avoiding the cutoff in Lemma~\ref{lem:transfer}};
  \fill[brick!10] (0.05,-0.02) rectangle (2.10,1.34);
  \fill[sea!5] (2.10,-0.02) rectangle (13.95,1.34);
  \fill[sea!12] (6.80,-0.02) rectangle (13.95,1.34);
  \draw[brick,dashed,thick] (2.10,0.18)--(2.10,1.39);
  \draw[sea,dashed,thick] (6.80,0.18)--(6.80,1.39);
  \node[brick,font=\footnotesize] at (1.08,1.12) {cutoff};
  \node[deep,font=\footnotesize] at (4.45,1.12) {safe zone $D_\delta$};
  \node[sea,font=\footnotesize] at (10.35,1.12) {interior support $A_\delta = \{r\ge L\delta\}$};
  \draw[deep,->,thick] (0.05,0.18)--(14.15,0.18) node[right,font=\footnotesize] {$r$};
  \foreach \a in {0.05,2.10,5.80,6.80}{
    \draw[deep] (\a,0.25)--(\a,0.11);
  }
  \node[deep,below right,inner sep=1.5pt,font=\footnotesize] at (0.05,0.08) {$0$};
  \node[deep,below,font=\footnotesize] at (2.10,0.08) {$K\delta$};
  \node[deep,below left,inner sep=2pt,font=\footnotesize] at (5.95,0.08) {$(L{-}1)\delta$};
  \node[deep,below right,inner sep=2pt,font=\footnotesize] at (6.70,0.08) {$L\delta$};
  \draw[sea,very thick] (5.80,0.52)--(7.80,0.52);
  \draw[sea,thick] (5.80,0.40)--(5.80,0.64) (7.80,0.40)--(7.80,0.64);
  \fill[sea] (6.80,0.52) circle (.06);
  \draw[sea,<->] (5.80,0.82)--(6.80,0.82) node[midway,above,inner sep=1pt,font=\scriptsize] {$\delta$};
  \node[deep,right,font=\footnotesize] at (8.00,0.54) {$r(B(x,\delta))\subset [(L{-}1)\delta,(L{+}1)\delta]$};
 \end{scope}

 \begin{scope}[shift={(0,0)}]
  \draw[rounded corners=5pt,fill=white,draw=soft!35] (-0.2,-0.15) rectangle (14.6,3.88);
  \node[deep,font=\footnotesize\bfseries] at (7.2,3.58) {(b) One fixed Fourier mode and two successive limits};

  \node[draw=brick!60,fill=brick!6,rounded corners=4pt,align=center,inner sep=5pt,font=\footnotesize,minimum width=13.2cm] (single) at (7.2,2.84)
   {\textbf{One scale ($u=v=w_\eps$)}\quad
    $\norm{Xw_\eps}_2\norm{\nabla w_\eps}_2=O(1)$\quad
    {\color{brick}(a bound for each fixed mode)}};

  \node[draw=sea!65,fill=sea!6,rounded corners=4pt,align=center,inner sep=6pt,font=\footnotesize,minimum width=13.2cm] (two) at (7.2,1.08)
   {\textbf{Two scales ($\eps\ll\delta$) in Lemma~\ref{lem:energy}:}\quad
    $\ip{Xw_\eps}{L_m w_\delta}=O(\eps/\delta)\xrightarrow{\eps\downarrow 0}0$\\[3pt]
    $\ip{L_m w_\eps}{S_\delta Xg_\delta}
    = \ip{L_m S_\delta w_\eps}{Xg_\delta}_{A_\delta}
    \xrightarrow{\eps\downarrow 0} \ip{L_m S_\delta w}{Xg_\delta}_{A_\delta}$\\[3pt]
    $\bigl|\ip{\nabla w_m}{\nabla(w_\delta)_m}\bigr|
    \le 2B\,\delta\norm{\nabla S_\delta w}_{L^2(D_\delta)}
    \xrightarrow{\delta\downarrow 0}0$ \quad {\color{sea}(fixed $w$, strong convergence)}};

  \draw[deep,thick,->] (single.south) -- (two.north);
 \end{scope}
\end{tikzpicture}
\caption{Geometry and order of limits in Proposition~\ref{prop:compact}. Above: for $h$ (and $Xg_\delta$) supported in $A_\delta$, every ball $B(x,\delta)$ stays separated from the cutoff $\{r\le K\delta\}$. Below: fixing the coarse scale $\delta$ lets $w_\eps\rightharpoonup w$ pass across the bounded operator $L_m S_\delta$ as $\eps\downarrow 0$, before $\delta\downarrow 0$ acts on the fixed limit $w$.}\label{fig:twoscale}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:compact}]
Let $w \in L^2(\nu)$ be a weak limit of $\{g_\eps\}$ along some subsequence; pass to that subsequence (still indexed by $\eps \downarrow 0$), so that $g_\eps \rightharpoonup w$ weakly in $L^2(\nu)$. Define $w_\eps = S_\eps g_\eps$. We first check that $w_\eps \rightharpoonup w$ in $L^2(\nu)$ as well. Indeed, any test function $\psi \in C_c^\infty(S\Reg)$ is supported in $A_\eps$ for all sufficiently small $\eps$, so the restricted symmetry in the proof of Lemma~\ref{lem:transfer} gives
\[
 \ip{w_\eps}{\psi} = \ip{S_\eps g_\eps}{\psi}_{A_\eps} = \ip{g_\eps}{S_\eps\psi} \longrightarrow \ip{w}{\psi},
\]
because $g_\eps \rightharpoonup w$ weakly and $S_\eps\psi \to \psi$ strongly in $L^2(\nu)$ by \eqref{eq:strong-smoothing}. Density of $C_c^\infty(S\Reg)$ and the uniform bound $\norm{w_\eps}_2 \le A$ yield $w_\eps \rightharpoonup w$.

Since $\supp g_\eps \subset A_\eps$, Lemma~\ref{lem:smoothing} ensures that each $w_\eps$ has compact spatial support in $\Reg$ with $\nabla w_\eps \in L^2(\nu)$, $Xw_\eps = S_\eps Xg_\eps$, and
\begin{equation}\label{eq:control}
 \norm{\nabla w_\eps}_2 \le CA\eps^{-1},\qquad
 \norm{Xw_\eps}_2 \le B\eps.
\end{equation}
Fix an angular index $m \in \mathbb Z$. Applying the single-scale estimate \eqref{eq:one-energy} to $w_\eps$ gives $\norm{\nabla(w_\eps)_m}_2^2 \le 4CAB$. Passing to a further subsequence (which may depend on $m$, while $w$ is already fixed), $\nabla(w_\eps)_m$ converges weakly in $L^2(\Reg, T^*\Reg\otimes E_m; \mathrm d\mu)$ to some section $\xi$. Testing against compactly supported smooth vector fields in each flat chart $U \subset \Reg$ and integrating by parts---using $(w_\eps)_m \rightharpoonup w_m$ in $L^2(U,\mathrm d\mu)$---identifies $\xi$ with the distributional gradient $\nabla w_m$. Hence $w_m$ has square-integrable horizontal first derivatives and
\begin{equation}\label{eq:weak}
 \nabla(w_\eps)_m \rightharpoonup \nabla w_m
 \qquad\text{in } L^2(\Reg, T^*\Reg\otimes E_m; \mathrm d\mu).
\end{equation}

\emph{Fix a coarse radius $\delta$ from this subsequence.} For any finer radius $\eps$ in the same subsequence, Lemma~\ref{lem:energy} applied to $u = w_\eps$ and $v = w_\delta$ gives
\begin{equation}\label{eq:cross}
 \frac12\ip{\nabla(w_\eps)_m}{\nabla(w_\delta)_m}
 = \ip{Xw_\eps}{L_m w_\delta} + \ip{L_m w_\eps}{Xw_\delta}.
\end{equation}
By \eqref{eq:Lm-bound} and \eqref{eq:control}, the first right-hand term satisfies
\[
 |\ip{Xw_\eps}{L_m w_\delta}|
 \le \norm{Xw_\eps}_2 \norm{\nabla w_\delta}_2
 \le CAB\frac{\eps}{\delta}.
\]
In the second term, locality of the distributional derivative gives $\supp(Xg_\delta) \subset \supp g_\delta \subset A_\delta$, and $Xw_\delta = S_\delta Xg_\delta$. Applying Lemma~\ref{lem:transfer} with $u = w_\eps$ and $h = Xg_\delta$ therefore yields
\[
 \ip{L_m w_\eps}{Xw_\delta}
 = \ip{L_m w_\eps}{S_\delta Xg_\delta}
 = \ip{L_m S_\delta w_\eps}{Xg_\delta}_{A_\delta}.
\]

\emph{Let $\eps \downarrow 0$ first.} For fixed $\delta$, the right-hand side is a continuous linear functional of $w_\eps \in L^2(\nu)$ (Lemma~\ref{lem:transfer}), so $w_\eps \rightharpoonup w$ gives $\ip{L_m S_\delta w_\eps}{Xg_\delta}_{A_\delta} \to \ip{L_m S_\delta w}{Xg_\delta}_{A_\delta}$. Meanwhile $\ip{Xw_\eps}{L_m w_\delta} \to 0$, and \eqref{eq:weak} passes the left-hand side of \eqref{eq:cross} to the limit against the fixed vector $\nabla(w_\delta)_m$, yielding the exact limit identity
\begin{equation}\label{eq:exact-limit}
 \frac12\ip{\nabla w_m}{\nabla(w_\delta)_m}
 = \ip{L_m S_\delta w}{Xg_\delta}_{A_\delta}.
\end{equation}
Applying Cauchy--Schwarz, \eqref{eq:Lm-bound}, and $\norm{Xg_\delta}_2 \le B\delta$ turns \eqref{eq:exact-limit} into
\begin{equation}\label{eq:key-bound}
 \left|\ip{\nabla w_m}{\nabla(w_\delta)_m}\right|
 \le 2B\,\delta\norm{\nabla S_\delta w}_{L^2(D_\delta)},
\end{equation}
where the input $w$ on the right is now fixed.

\emph{Let $\delta \downarrow 0$ along the same subsequence.} By \eqref{eq:strong-smoothing} applied to the fixed field $w \in L^2(\nu)$, the right-hand side of \eqref{eq:key-bound} converges to $0$. On the left-hand side, pairing the fixed vector $\nabla w_m$ with the weakly convergent sequence \eqref{eq:weak} gives $\ip{\nabla w_m}{\nabla(w_\delta)_m} \to \norm{\nabla w_m}_2^2$. Hence $\nabla w_m = 0$ a.e.\ on $\Reg$ for every $m \in \mathbb Z$.

On each connected flat disk $U \subset \Reg$, every Fourier mode $w_m$ has zero weak gradient and is therefore a.e.\ constant on $U$; by connectedness, overlapping disks inside any connected flat chart share the same constants, so every $w_m$ is a.e.\ constant on each connected flat chart. Completeness of the angular Fourier basis $\{e^{im\theta}\}_{m\in\mathbb Z}$ in $L^2(\Sone,\mathrm d\sigma)$ implies that $w$ agrees a.e.\ on every connected flat chart with a function of $\theta$ alone, so $w \in \Par$.
\end{proof}

One might ask whether the two-step limit in Proposition~\ref{prop:compact} can be bypassed by an operator-norm bound on $\delta\nabla S_\delta$, which would also open the door to quantitative convergence rates. The next proposition shows that no such uniform decay holds on $L^2(\nu)$.

\begin{proposition}[Failure of uniform operator-norm decay]\label{prop:failure}
For any sufficiently small $\delta > 0$, the scaled gradient operator $F \mapsto \delta\nabla S_\delta F$ on $L^2(\nu)$ does not decay to zero in operator norm: there exist a constant $c_0 > 0$ and a family of functions $F_\delta \in C_c^\infty(S\Reg)$ with $\sup_\delta\norm{F_\delta}_2 < \infty$ such that $\norm{\delta\nabla S_\delta F_\delta}_{L^2(D_\delta)} \ge c_0$ for all sufficiently small $\delta > 0$.
\end{proposition}

\begin{proof}
Fix a flat coordinate disk $B(x_0, 2r_0) \subset \Reg$ and a smooth spatial cutoff $\chi \in C_c^\infty(B(x_0, 2r_0))$ satisfying $\chi \equiv 1$ on $B(x_0, r_0)$. Choose $\xi \ne 0$ small enough that
\[
 c_\xi = \int_{\mathbb R^2} \rho(y)\,e^{-i\xi y_1}\,\mathrm dy \ne 0,
\]
which is possible because $c_0 = \int \rho = 1$ and $\xi \mapsto c_\xi$ is continuous. For each $\delta > 0$, define $F_\delta(x,\theta) = \chi(x)e^{i\xi x_1/\delta}$ on $B(x_0, 2r_0)$ and extend by zero outside $B(x_0, 2r_0)$. Then $\norm{F_\delta}_2 \le \norm{\chi}_{L^2(\mu)}$ is uniformly bounded. For all $\delta > 0$ sufficiently small that $B(x_0, 2r_0) \subset D_\delta$ and $\delta < r_0/2$, every point $x \in B(x_0, r_0/2)$ satisfies $B(x,\delta) \subset B(x_0, r_0)$ where $\chi \equiv 1$, and Euclidean convolution gives
\[
 S_\delta F_\delta(x,\theta)
 = \int_{|y|\le\delta} \delta^{-2}\rho(y/\delta) e^{i\xi(x_1-y_1)/\delta}\,\mathrm dy
 = c_\xi e^{i\xi x_1/\delta}.
\]
Differentiating yields $\delta\,\partial_{x_1}S_\delta F_\delta(x,\theta) = i\xi c_\xi e^{i\xi x_1/\delta}$ on $B(x_0, r_0/2) \times \Sone$, whence
\[
 \norm{\delta\nabla S_\delta F_\delta}_{L^2(D_\delta)} \ge |\xi c_\xi|\,\mu\bigl(B(x_0,r_0/2)\bigr)^{1/2} > 0. \qedhere
\]
\end{proof}

Thus Proposition~\ref{prop:failure} explains why passing to the fixed weak limit $w$ before sending $\delta \downarrow 0$ is structurally built into the proof of Proposition~\ref{prop:compact}, and why the method produces qualitative ergodicity without an explicit rate. (Note that the test family $F_\delta$ in Proposition~\ref{prop:failure} isolates the smoothing estimate; its transport derivative $X F_\delta$ is of order $\delta^{-1}$ rather than $\delta$.)

\section{Orbit-segment averages and holonomy rigidity}\label{sec:identification}

We return to the cutoff and long averages of OpenAI~\cite[Section~5, Proposition~5]{oai26a}. The cutoff tests the entire orbit segment. This keeps the averaging interval the same for every retained initial state and lets us compute the transport derivative from its endpoints. We measure the discarded part by the $L^2$ mass of $f$ on the excluded set.

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
Let $f \in L^2(\nu)$ satisfy $U_t f = f$ for every $t \in \mathbb R$. For $\tau \ge 0$, set
\[
 \omega_f(\tau) = \sup_{\nu(E) \le \tau} \norm{f\,\charact_E}_2.
\]
By absolute continuity of the integrable function $|f|^2$ with respect to the finite measure $\nu$, we have $\omega_f(\tau) \to 0$ as $\tau \downarrow 0$.

Fix $L = L(M)$ as in Proposition~\ref{prop:compact}, fix a truncation parameter $0 < s < 1$, and let $0 < \eps < s$ be sufficiently small. Put $T_\eps = s/\eps$ and define the good trajectory set
\[
 G_\eps = \bigl\{z \in \Omega : r(\Phi_t z) > L\eps \text{ for all } 0 \le t \le T_\eps\bigr\},
\]
where $\Omega \subset S\Reg$ is the full-measure domain of $\Phi_t$. For each $z \in \Omega$, the path $t \mapsto r(\Phi_t z)$ is continuous on $[0,T_\eps]$, so the infimum over $[0,T_\eps]$ coincides with the infimum over $[0,T_\eps]\cap\mathbb Q$ and $G_\eps$ is measurable. Choose an integer $N = \lceil T_\eps/\eps\rceil$ and uniform mesh points $t_k = k T_\eps/N$ ($k=0,1,\ldots,N$) of spacing $T_\eps/N \le \eps$. Since $r$ is $1$-Lipschitz along unit-speed trajectories, any $z \in \Omega \setminus G_\eps$ satisfying $r(\Phi_t z) \le L\eps$ at some $t \in [0,T_\eps]$ has a mesh point $t_k$ with $|t - t_k| \le \eps$, forcing $r(\Phi_{t_k} z) \le (L+1)\eps < (L+2)\eps$ (Figure~\ref{fig:clearance}(b)). By $\Phi_t$-invariance of $\nu$, \eqref{eq:tip-area}, and $\eps < s < 1$,
\begin{equation}\label{eq:bad-set}
 \nu(G_\eps^c)
 \le (N+1)\,\nu(\{r < (L+2)\eps\})
 \le C(2 + T_\eps/\eps)\eps^2
 = C(2\eps^2 + s)
 \le C_0 s,
\end{equation}
where $C_0$ depends only on $M$ and $L$.

Define the truncated field and its backward orbit-segment average in $L^2(\nu)$ by
\begin{equation}\label{eq:approximants}
 a_\eps = f\,\charact_{G_\eps}, \qquad
 g_\eps = \frac1{T_\eps}\int_0^{T_\eps} U_{-t} a_\eps\,\dd t.
\end{equation}
Because $U_{-t} a_\eps(z) = a_\eps(\Phi_{-t}z)$ vanishes unless $\Phi_{-t}z \in G_\eps$, and $u \in G_\eps$ forces $r(\Phi_t u) > L\eps$ for $0 \le t \le T_\eps$, every integrand $U_{-t}a_\eps$ is supported in $\{r \ge L\eps\}$. Hence $\supp g_\eps \subset \{r \ge L\eps\}$. Using $U_{-t}f = f$ in $L^2(\nu)$, unitarity, and \eqref{eq:bad-set}, we have
\[
 \norm{g_\eps}_2 \le \norm{a_\eps}_2 \le \norm{f}_2,\qquad
 \norm{g_\eps - f}_2 \le \norm{a_\eps - f}_2 = \norm{f\,\charact_{G_\eps^c}}_2 \le \omega_f(C_0 s).
\]
To compute $Xg_\eps$ without differentiating the indicator $\charact_{G_\eps}$, translate the time variable in \eqref{eq:approximants}: for any $h \ne 0$,
\[
 \frac{U_h g_\eps - g_\eps}{h}
 = \frac1{T_\eps}\left(\frac1h\int_{-h}^0 U_{-u} a_\eps\,\dd u
 - \frac1h\int_{T_\eps-h}^{T_\eps} U_{-u} a_\eps\,\dd u\right).
\]
By strong continuity of $t \mapsto U_{-t}a_\eps$ in $L^2(\nu)$, as $h \to 0$ this difference quotient converges in $L^2(\nu)$ to $T_\eps^{-1}(a_\eps - U_{-T_\eps}a_\eps)$. Testing against any $\psi \in C_c^\infty(S\Reg)$ yields
\[
 \ip{T_\eps^{-1}(a_\eps - U_{-T_\eps}a_\eps)}{\psi}
 = \lim_{h\to 0}\ip{\frac{U_h g_\eps - g_\eps}{h}}{\psi}
 = \lim_{h\to 0}\ip{g_\eps}{\frac{U_{-h}\psi - \psi}{h}}
 = -\ip{g_\eps}{X\psi},
\]
so $Xg_\eps = T_\eps^{-1}(a_\eps - U_{-T_\eps}a_\eps)$ distributionally on $S\Reg$. Using $U_{-T_\eps}f = f$ again gives $a_\eps - U_{-T_\eps}a_\eps = (a_\eps - f) + U_{-T_\eps}(f - a_\eps)$, whence
\[
 \norm{Xg_\eps}_2
 \le \frac{2\norm{a_\eps - f}_2}{T_\eps}
 \le \frac{2\omega_f(C_0 s)}{s}\,\eps.
\]

For each fixed $s \in (0,1)$, the family $\{g_\eps\}_{\eps\downarrow 0}$ therefore satisfies \eqref{eq:criterion} with $A = \norm{f}_2$ and $B = 2\omega_f(C_0 s)/s < \infty$. By weak compactness in $L^2(\nu)$ and Proposition~\ref{prop:compact}, any sequence $\eps \downarrow 0$ has a subsequence along which $g_\eps \rightharpoonup w^{(s)}$ for some $w^{(s)} \in \Par$. Since $g_\eps - f \rightharpoonup w^{(s)} - f$, weak lower semicontinuity of the norm yields
\[
 \norm{w^{(s)} - f}_2 \le \liminf_{\eps\downarrow 0}\norm{g_\eps - f}_2 \le \omega_f(C_0 s).
\]
Letting $s \downarrow 0$, we obtain $w^{(s)} \to f$ strongly in $L^2(\nu)$. Since $\Par$ is closed in $L^2(\nu)$, it follows that $f \in \Par$.

It remains to verify the isometric identification $\Par \simeq L^2(\Sone,\mathrm d\sigma)^{\Hol(\Reg)}$. Fix the base point $x_0 \in \Reg$ and oriented orthonormal frame $\mathcal F_0$ (realized by a flat coordinate chart $U_0$ around $x_0$). If $f \in \Par$, then on every connected flat chart $U \subset \Reg$, each angular Fourier mode $f_m$ agrees a.e.\ with a constant $c_m(U) \in \mathbb C$. Set $c_m = c_m(U_0)$. Around any piecewise smooth regular loop $\gamma$ based at $x_0$ covered by a chain of flat charts $U_0, U_1, \ldots, U_k = U_0$, the overlaps determine rotation angles $\varphi_1,\ldots,\varphi_k$ satisfying $c_m(U_j) = e^{-im\varphi_j}c_m(U_{j-1})$. Since parallel transport of $\mathcal F_0$ around $\gamma$ rotates $\mathcal F_0$ by $\omega = \sum_{j=1}^k \varphi_j \pmod{2\pi}$, returning to $U_0$ enforces
\[
 c_m = e^{-im\omega} c_m \qquad \text{for every } \omega \in \Hol(\Reg).
\]
Moreover, $|c_m(U)| = |c_m|$ on every chart $U$, so integrating fiberwise over $\Reg$ against the probability measure $\mu$ and applying Parseval's identity gives $\sum_{m\in\mathbb Z} |c_m|^2 = \norm{f}_2^2$. Thus $F(\theta) = \sum_{m\in\mathbb Z} c_m e^{im\theta}$ lies in $L^2(\Sone,\mathrm d\sigma)^{\Hol(\Reg)}$ with $\norm{F}_{L^2(\mathrm d\sigma)} = \norm{f}_2$, and $f$ is recovered from $F$ by parallel transport along any path from $x_0$ (path-independent because $F$ is $\Hol(\Reg)$-invariant).

Conversely, every finite trigonometric sum $F_N(\theta) = \sum_{|m|\le N} c_m e^{im\theta} \in L^2(\Sone,\mathrm d\sigma)^{\Hol(\Reg)}$ has $c_m = 0$ whenever $e^{im\omega} \ne 1$ for some $\omega \in \Hol(\Reg)$, and therefore extends by parallel transport along paths from $x_0$ to a smooth, well-defined function $\widetilde F_N$ on $S\Reg$ with $\norm{\widetilde F_N}_2 = \norm{F_N}_{L^2(\mathrm d\sigma)}$. Along every regular geodesic in $\Omega$, the velocity vector is parallel-transported, so $\widetilde F_N \circ \Phi_t = \widetilde F_N$ everywhere on $\Omega$. Passing to the $L^2(\nu)$ limit as $N \to \infty$ embeds $L^2(\Sone,\mathrm d\sigma)^{\Hol(\Reg)}$ isometrically into the $U_t$-invariant subspace of $L^2(\nu)$, establishing \eqref{eq:classification}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cone}]
The flow $\Phi_t$ is ergodic if and only if every $U_t$-invariant $f \in L^2(\nu)$ is constant a.e.\ (if $E$ is invariant, $\charact_E$ is invariant; conversely, if $f$ is nonconstant and invariant, some level set of $\operatorname{Re} f$ or $\operatorname{Im} f$ is a nontrivial invariant set). By \eqref{eq:classification}, constancy of all invariant functions is equivalent to $L^2(\Sone,\mathrm d\sigma)^{\Hol(\Reg)} = \mathbb C\mathbf 1$, which holds if and only if for every $m \ne 0$ there is some $\omega \in \Hol(\Reg)$ with $e^{im\omega} \ne 1$. Since any infinite subgroup of the compact group $SO(2)$ contains elements arbitrarily close to the identity and hence is dense, every proper closed subgroup of $SO(2)$ is finite cyclic. Thus triviality of all nonzero characters is equivalent to $\Hol(\Reg)$ being dense in $SO(2)$, whereas for a finite holonomy group of order $q \ge 1$ the group is generated by rotation through $2\pi/q$ and the surviving Fourier indices are given by $e^{2\pi i m/q} = 1$, i.e.\ $q \mid m$.
\end{proof}

\begin{remark}[Criticality of the area exponent and flatness]\label{rem:restrictions}
Two structural features of the proof above do not relax directly:
\begin{enumerate}
\item \emph{Criticality of the exponent $2$ in \eqref{eq:tip-area}.} If the neighborhood measure of the singular set scaled only as $O(\eps^\kappa)$ with $\kappa < 2$ (as happens, for instance, along codimension-$1$ boundary components where $\kappa = 1$), the mesh count in \eqref{eq:bad-set} at horizon $T_\eps = s/\eps$ would yield $O(s\eps^{\kappa-2} + \eps^\kappa)$, blowing up as $\eps \downarrow 0$ rather than remaining $O(s)$.
\item \emph{Essential role of flatness.} Flatness enters twice in an essential way: first in the Stokes integration-by-parts identity \eqref{eq:stokes}, and second in the exact commutation $S_\delta L_m = L_m S_\delta$ in Lemma~\ref{lem:transfer}. On a surface of nonzero curvature, both identities acquire connection and curvature error terms that are not controlled by the present estimates.
\end{enumerate}
\end{remark}

\section{Polygonal billiards via the metric double}\label{sec:polygon}

We now deduce the invariant-space classification and ergodicity criterion for polygonal billiards (Corollary~\ref{cor:polygon}) by passing to the metric double of the polygon. Care is needed only to confirm that nonconvex reflex vertices pose no difficulty and that the compatibility across glued sides translates parallel invariance into reflection invariance on the single-table angular fiber.

\begin{proof}[Proof of Corollary~\ref{cor:polygon}]
Form the metric double $M_P$ by gluing two copies $P^+ = \overline P$ (carrying the standard orientation of $\mathbb R^2$) and $P^- = \overline P$ (carrying the opposite orientation) isometrically along corresponding boundary points of $\partial P$. Then $M_P$ is a compact, connected, oriented Euclidean cone surface without boundary, of total area $|M_P| = 2|P|$. Across the interior of any side $e \subset \partial P$ of direction $\eta \in \mathbb R/\pi\mathbb Z$, reflecting $P^-$ across the line containing $e$ reverses its orientation back to the standard one and glues $P^+$ and $P^-$ along $e$ into an ordinary oriented flat disk (Figure~\ref{fig:double_billiard}(b)). At a vertex $v$ of $P$ with interior angle $\alpha \in (0,2\pi)$, gluing the two sectors of angle $\alpha$ produces a cone point of total cone angle $\beta = 2\alpha$ (Figure~\ref{fig:double_billiard}(a)). In particular, a reflex vertex ($\pi < \alpha < 2\pi$) gives a cone point of angle $2\alpha \in (2\pi, 4\pi)$, which is covered by Theorem~\ref{thm:rigidity}.

Let $p_{\mathrm{fold}} \colon M_P \to \overline P$ be the canonical folding projection identifying $P^+$ and $P^-$. The complement in $M_P^\circ$ of the open seams $\bigcup_e \operatorname{int}(e)$ is the disjoint union $\operatorname{int}(P^+) \sqcup \operatorname{int}(P^-)$. Because each seam is a straight geodesic segment in a flat chart, the set of states in $S(M_P^\circ)$ whose geodesic lies along a seam is $2$-dimensional and has $\nu$-measure zero. Away from the seams and this null tangent set, the differential $\pi_{\mathrm{fold}} = \mathrm d p_{\mathrm{fold}} \colon S(M_P^\circ \setminus \text{seams}) \to P \times \Sone$ is everywhere two-to-one, locally isometric on both sheets, and pushes forward $\nu = (2|P|)^{-1}\dA\,\mathrm d\sigma$ to $\mu_P = |P|^{-1}\mathrm dx\,\mathrm d\sigma$.

On any compact nonsingular segment $\gamma([-T,T]) \subset M_P^\circ$ of a regular trajectory avoiding the vertices and not tangent to any seam, $\gamma([-T,T])$ can be covered by finitely many small flat disks, each meeting at most one seam; a straight line segment crosses a single seam at most once, so reflection times cannot accumulate on compact intervals. Across an interior point of a side $e$ of direction $\eta$, the unfolded flat chart identifies $P^-$ with its reflection across $e$, so a straight crossing of $e$ folds back to specular reflection $\theta \mapsto 2\eta - \theta$ on $P$. Consequently, $\pi_{\mathrm{fold}}$ intertwines the geodesic flow $\Phi_t$ on $(S(M_P^\circ),\nu)$ with the billiard flow $\Psi_t$ on $(P\times\Sone,\mu_P)$ almost everywhere.

Now let $f \in L^2(\mu_P)$ be invariant under the billiard flow. Its lift $\tilde f = f \circ \pi_{\mathrm{fold}} \in L^2(S(M_P^\circ),\nu)$ is invariant under $\Phi_t$, so Theorem~\ref{thm:rigidity} places $\tilde f$ in $\Par$. Restricting $\tilde f$ to the connected flat chart $\operatorname{int}(P^+)$, where $\pi_{\mathrm{fold}}(x^+,\theta) = (x,\theta)$, shows that $f(x,\theta) = F(\theta)$ $\mu_P$-a.e.\ for some $F \in L^2(\Sone,\mathrm d\sigma)$. Choose next any oriented flat chart $U \subset M_P^\circ$ crossing the interior of a side $e$ of direction $\eta$, oriented so that $U \cap \operatorname{int}(P^+)$ has standard coordinates in $P$. On the opposite half-disk $U \cap \operatorname{int}(P^-)$, the unfolded folding map is orthogonal reflection across the line of direction $\eta$, whose differential sends chart angle $\theta$ to physical angle $2\eta - \theta$. Hence
\[
 \tilde f(x,\theta) = \begin{cases}
  F(\theta) & \text{a.e.\ on } (U \cap \operatorname{int}(P^+))\times\Sone,\\
  F(2\eta - \theta) & \text{a.e.\ on } (U \cap \operatorname{int}(P^-))\times\Sone.
 \end{cases}
\]
Because $U$ is a single connected flat chart and $\tilde f \in \Par$, there is a single angular function $G_U \in L^2(\Sone,\mathrm d\sigma)$ such that $\tilde f(x,\theta) = G_U(\theta)$ a.e.\ on $U \times \Sone$. Comparing both positive-area half-disks yields
\[
 F(\theta) = G_U(\theta) = F(2\eta - \theta) \qquad \text{in } L^2(\Sone,\mathrm d\sigma).
\]
This holds for every side $e$ of $P$, so $F \in L^2(\Sone,\mathrm d\sigma)^{H_P}$. Conversely, if $F \in L^2(\Sone,\mathrm d\sigma)^{H_P}$, approximating $F$ in $L^2(\Sone)$ by finite $H_P$-invariant trigonometric polynomials (or checking directly on full-measure trajectories that experience finitely many transverse reflections in bounded time) shows that $(x,\theta) \mapsto F(\theta)$ is invariant under free flight and specular reflections, and hence billiard-invariant in $L^2(\mu_P)$.

For the ergodicity criterion, suppose first that some vertex $v$ of $P$ has interior angle $\alpha$ with $\alpha/\pi \notin \mathbb Q$. On $M_P$, a simple loop around $v$ encloses cone angle $2\alpha$ and therefore carries linear holonomy rotation $\pm(2\pi - 2\alpha) \equiv \mp 2\alpha \pmod{2\pi}$ (Figure~\ref{fig:double_billiard}(a)). Since $\alpha/\pi$ is irrational, the powers of this rotation are dense in $SO(2)$, so $\Hol(M_P^\circ)$ is dense in $SO(2)$. By Corollary~\ref{cor:cone}, the geodesic flow on $M_P$ is ergodic, and hence its factor---the billiard flow on $P$---is ergodic. Equivalently, the reflections in the two adjacent sides meeting at $v$ compose in $H_P$ to rotation by $\pm 2\alpha$, forcing any $H_P$-invariant $F \in L^2(\Sone)$ to be constant.

Conversely, suppose all interior angles $\alpha_0,\ldots,\alpha_{n-1}$ of $P$ are rational multiples of $\pi$. Denote the sides in cyclic order around $\partial P$ by $e_0,\ldots,e_{n-1}$ with undirected directions $\eta_j \in \mathbb R/\pi\mathbb Z$. At each vertex, adjacent side directions differ modulo $\pi$ by $\pm\alpha_j \in \pi\mathbb Q$. Tracing around the finite polygon shows that all $\eta_j - \eta_0$ belong to $\pi\mathbb Q$, so there exist a reference angle $\eta_0$ and a positive integer $q \ge 1$ such that $\eta_j \in \eta_0 + (\pi/q)\mathbb Z \pmod{\pi}$ for every $j$. Then the nonconstant function
\[
 F(\theta) = \cos\bigl(q(\theta - \eta_0)\bigr)
\]
satisfies $F(2\eta_j - \theta) = \cos\bigl(q(2\eta_j - 2\eta_0) - q(\theta-\eta_0)\bigr) = \cos\bigl(q(\theta-\eta_0)\bigr) = F(\theta)$ for every side $e_j$, and is invariant during free flight. Thus the billiard flow is nonergodic.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
 \begin{scope}[shift={(0,0)}]
  \draw[rounded corners=5pt,fill=white,draw=soft!35] (-0.2,-0.58) rectangle (7.15,3.38);
  \node[deep,font=\footnotesize\bfseries] at (3.47,3.10) {(a) Metric double $M_P$ and reflex holonomy};

  \coordinate (A1) at (0.48,0.40);
  \coordinate (A2) at (2.72,0.40);
  \coordinate (A3) at (2.72,1.40);
  \coordinate (A4) at (1.65,1.40); 
  \coordinate (A5) at (1.65,2.55);
  \coordinate (A6) at (0.48,2.55);
  \fill[sea!10] (A1)--(A2)--(A3)--(A4)--(A5)--(A6)--cycle;
  \draw[deep,thick] (A1)--(A2)--(A3)--(A4)--(A5)--(A6)--cycle;
  \node[deep] at (1.06,0.96) {$P^+$};
  \draw[brick,thick] ($(A4)+(90:0.29)$) arc[start angle=90,end angle=360,radius=0.29];
  \fill[brick] (A4) circle (0.056);
  \node[brick,font=\scriptsize] at (1.16,1.76) {$\alpha > \pi$};

  \coordinate (B1) at (6.48,0.40);
  \coordinate (B2) at (4.24,0.40);
  \coordinate (B3) at (4.24,1.40);
  \coordinate (B4) at (5.31,1.40);
  \coordinate (B5) at (5.31,2.55);
  \coordinate (B6) at (6.48,2.55);
  \fill[amber!10] (B1)--(B2)--(B3)--(B4)--(B5)--(B6)--cycle;
  \draw[deep,thick] (B1)--(B2)--(B3)--(B4)--(B5)--(B6)--cycle;
  \node[deep] at (5.90,0.96) {$P^-$};
  \draw[brick,thick] ($(B4)+(180:0.29)$) arc[start angle=180,end angle=450,radius=0.29];
  \fill[brick] (B4) circle (0.056);

  \draw[sea,dashed,<->] (2.82,0.90) -- (4.14,0.90) node[midway,above,font=\scriptsize] {glued};
  \draw[brick,dashed,<->] (1.76,2.02) -- (5.20,2.02) node[midway,above,font=\scriptsize] {glued};

  \node[deep,align=center,font=\scriptsize] at (3.47,-0.22) {cone angle $2\alpha$ (can exceed $2\pi$);\\[-1pt] loop holonomy $\pm(2\pi - 2\alpha) \bmod 2\pi$};
 \end{scope}

 \begin{scope}[shift={(7.55,0)}]
  \draw[rounded corners=5pt,fill=white,draw=soft!35] (-0.15,-0.58) rectangle (7.20,3.38);
  \node[deep,font=\footnotesize\bfseries] at (3.52,3.10) {(b) Unfolded flat chart $U$ across side $e$};

  \coordinate (C) at (3.72,1.50);
  \begin{scope}
   \clip (C) circle (1.22);
   \fill[sea!11] (1.0,1.50) -- (6.3,2.75) -- (6.3,0.0) -- (1.0,0.0) -- cycle;
   \fill[amber!11] (1.0,1.50) -- (6.3,2.75) -- (1.0,3.2) -- cycle;
  \end{scope}
  \draw[deep,dashed,thick] (C) circle (1.22);
  \draw[deep,very thick] ($(C)+(-166:1.36)$) -- ($(C)+(14:1.36)$) node[right,font=\scriptsize] {side $e$ ($\eta$)};

  \draw[sea,very thick,->] ($(C)+(-115:1.08)$) -- ($(C)+(65:1.08)$);
  \node[sea,font=\scriptsize] at (1.15,0.82) {$U\cap P^+$: $F(\theta)$};
  \node[amber!85!black,font=\scriptsize] at (1.22,2.24) {$U\cap P^-$: $F(2\eta{-}\theta)$};

  \fill[deep] (3.49,1.02) circle (0.044);
  \draw[brick,thick,->] (3.49,1.02) -- ++(65:0.40) node[left=1pt,font=\scriptsize,inner sep=1.2pt] {$\theta$};
  \fill[deep] (3.94,1.94) circle (0.044);
  \draw[brick,thick,->] (3.94,1.94) -- ++(-37:0.40) node[right=1pt,font=\scriptsize,inner sep=1.2pt] {$2\eta{-}\theta$};

  \node[deep,align=center,font=\scriptsize] at (3.52,-0.22) {parallel in $U$ $\implies$ $F(\theta) = F(2\eta - \theta)$ in $L^2(\Sone)$};
 \end{scope}
\end{tikzpicture}
\caption{Metric double and reflection compatibility in Corollary~\ref{cor:polygon}. Left: gluing $P^+$ and $P^-$ yields cone angle $2\alpha > 2\pi$ at a reflex vertex, with holonomy $\mp 2\alpha\pmod{2\pi}$. Right: in a connected flat chart $U$ straddling a side $e$ of direction $\eta$, the lifted invariant $\tilde f \in \Par$ must match $F(\theta)$ on $U\cap P^+$ and $F(2\eta-\theta)$ on $U\cap P^-$.}\label{fig:double_billiard}
\end{figure}

\section{Spatially averaged two-point counting}\label{sec:counts}

Theorem~\ref{thm:rigidity} and Corollary~\ref{cor:polygon} also govern a weak, spatially averaged form of point-to-point billiard counting. In contrast to the power-saving $L^2$ error bounds proved in~\cite[Part~III]{hu26} from a fixed regular source on compact translation surfaces of genus $g \ge 2$ and rational polygons, here no rationality assumption is imposed; at the same time, stating the exact $L^2$ operator topology clarifies the limits of what an invariant-space theorem can yield for individual pairs of endpoints.

For $x, y \in P$ and $m \in \mathbb Z$, sum over all regular billiard paths $\gamma$ from $x$ to $y$ of length $0 < t_\gamma \le R$ (avoiding vertices and tangential hits, and including the direct path with no reflections when the open segment $(x,y)$ lies in $P$). Writing $\theta_i(\gamma)$ and $\theta_e(\gamma)$ for the initial and arrival directions of $\gamma$, set
\[
 K_R^m(x,y) = \frac1{\pi R^2}\sum_{\gamma : x \to y,\ 0 < t_\gamma \le R} e^{im(\theta_e(\gamma) - \theta_i(\gamma))}.
\]
Let $\Pi_{H_P}$ denote the orthogonal projection in $L^2(\Sone,\mathrm d\sigma)$ onto $L^2(\Sone,\mathrm d\sigma)^{H_P}$, and write $e_m(\theta) = e^{im\theta}$.

\begin{corollary}[Spatially averaged two-point count]\label{cor:counts}
For every $m \in \mathbb Z$ and every $\varphi \in L^2(P,\mathrm dx/|P|)$,
\begin{equation}\label{eq:count}
 \int_P K_R^m(\,\cdot\,, y)\varphi(y)\,\mathrm dy
 \ \longrightarrow\
 \norm{\Pi_{H_P} e_m}_2^2\,\frac1{|P|}\int_P \varphi(y)\,\mathrm dy
 \qquad\text{in } L^2(P,\mathrm dx/|P|)
\end{equation}
as $R \to \infty$. In particular, the limiting coefficient equals $1$ when $m = 0$, and vanishes for every $m \ne 0$ whenever $P$ has an interior angle that is an irrational multiple of $\pi$. (When $P$ is rational and the side-reflection group $H_P$ has rotation subgroup of order $q$, the coefficient equals $1/2$ for $m \in q\mathbb Z \setminus \{0\}$ and $0$ for $q \nmid m$.)
\end{corollary}

\begin{proof}
Let $V_t F = F \circ \Psi_t$ be the unitary billiard group on $L^2(P\times\Sone,\mu_P)$, and define the isometric embedding $J_m \colon L^2(P,\mathrm dx/|P|) \to L^2(P\times\Sone,\mu_P)$ by $(J_m\varphi)(x,\theta) = e_m(\theta)\varphi(x)$. Its adjoint is $(J_m^* G)(x) = \int_{\Sone} G(x,\theta)e^{-im\theta}\,\mathrm d\sigma(\theta)$. Since folding intertwines $V_t$ with the restriction of $U_t$ to lifted functions, $V_t$ is strongly continuous. Consider the contractions
\[
 B_R = \frac2{R^2}\int_0^R t V_t\,\dd t \qquad (R > 0).
\]
Each $B_R$ fixes every $V_t$-invariant function. On any coboundary $b - V_h b$ ($b \in L^2(\mu_P)$, $h \in \mathbb R$), shifting the integration interval for $R > |h|$ bounds $\norm{B_R(b - V_h b)}_2 \le 4|h|\norm{b}_2/R \to 0$ as $R \to \infty$. By unitarity of $V_t$, the orthogonal complement of $\operatorname{span}\{b - V_h b : b \in L^2(\mu_P),\, h \in \mathbb R\}$ is precisely the $V_t$-invariant subspace. Because $\norm{B_R}_{\mathrm{op}} \le 1$, density implies that $B_R$ converges strongly on $L^2(\mu_P)$ to the orthogonal projection $P_{\mathrm{inv}}$ onto the invariant space. By Corollary~\ref{cor:polygon}, $P_{\mathrm{inv}}$ acts as spatial averaging followed by $\Pi_{H_P}$, so for every $\varphi \in L^2(P,\mathrm dx/|P|)$,
\[
 J_m^* B_R J_m \varphi \longrightarrow J_m^* P_{\mathrm{inv}} J_m \varphi
 = \ip{\Pi_{H_P} e_m}{e_m}\,\frac1{|P|}\int_P \varphi(y)\,\mathrm dy
 = \norm{\Pi_{H_P} e_m}_2^2\,\frac1{|P|}\int_P \varphi(y)\,\mathrm dy
\]
in $L^2(P,\mathrm dx/|P|)$ as $R \to \infty$.

To identify $J_m^* B_R J_m \varphi$ with the left-hand side of \eqref{eq:count}, fix any $x \in P$ and partition the full-measure subset of $(t,\theta) \in (0,R]\times\Sone$ avoiding vertex hits, seam tangencies, and endpoints on $\partial P$ into disjoint open sets $\Omega_{x,w}$ indexed by the countable set of finite reflection words $w$ (including the empty word). On each $\Omega_{x,w}$, sequential unfolding along $w$ sends the endpoint $\Psi_t(x,\theta)$ via a fixed Euclidean isometry $A_w$ to $x + t(\cos\theta,\sin\theta)$. The map $(t,\theta) \mapsto y = A_w^{-1}(x + t(\cos\theta,\sin\theta))$ is injective on $\Omega_{x,w}$ with Jacobian $t$, transforming $2t\,\dd t\,\mathrm d\sigma/R^2 = t\,\dd t\,\mathrm d\theta/(\pi R^2)$ into $\mathrm dy/(\pi R^2)$ and producing the phase $e^{im(\theta_e(\gamma)-\theta_i(\gamma))}$.

For $m = 0$ and $\varphi \equiv 1$, $J_0\mathbf 1 = \mathbf 1$ is $V_t$-invariant, while monotone convergence over the countable family of reflection words gives $\int_P K_R^0(x,y)\,\mathrm dy = \int_0^R \int_{\Sone} 2t\,\dd t\,\mathrm d\sigma/R^2 = 1$ for every $x \in P$. By path reversal $K_R^0(x,y) = K_R^0(y,x)$, we also have $\int_P K_R^0(x,y)\,\mathrm dx = 1$ for every $y \in P$. Since $|K_R^m(x,y)| \le K_R^0(x,y)$, Schur's test shows that $\int_P K_R^0(x,y)|\varphi(y)|\,\mathrm dy < \infty$ for a.e.\ $x \in P$ whenever $\varphi \in L^2(P)$, justifying term-by-term integration over the countable word decomposition and giving $(J_m^* B_R J_m\varphi)(x) = \int_P K_R^m(x,y)\varphi(y)\,\mathrm dy$ a.e.\ on $P$.

Finally, $e_0 = \mathbf 1$ is always $H_P$-invariant, giving coefficient $1$ at $m=0$. If $P$ has an irrational interior angle, Corollary~\ref{cor:polygon} gives $L^2(\Sone)^{H_P} = \mathbb C\mathbf 1$, so $\Pi_{H_P}e_m = 0$ for all $m \ne 0$. If $P$ is rational and the rotation subgroup of $H_P$ has order $q$ with reflection $\theta \mapsto 2\eta_0 - \theta$ in $H_P$, then $L^2(\Sone)^{H_P}$ is spanned by $\{\cos(kq(\theta-\eta_0)) : k \ge 0\}$, so $\Pi_{H_P}e_m = 0$ for $q \nmid m$ while $\Pi_{H_P}e_m(\theta) = \frac12(e^{im\theta} + e^{im(2\eta_0-\theta)})$ has squared norm $1/2$ for $m \in q\mathbb Z \setminus \{0\}$.
\end{proof}

We emphasize the exact scope of \eqref{eq:count}: the convergence tests a fixed spatial function $\varphi \in L^2(P,\mathrm dx/|P|)$ in the strong operator topology. It does not imply a uniform $L^2(P\times P)$ Hilbert--Schmidt bound for $K_R^m$, a pointwise asymptotic for prescribed pairs $(x,y)$, or any quantitative rate of convergence. Likewise, Theorem~\ref{thm:rigidity} and Corollary~\ref{cor:counts} probe only the spectral projection at time frequency zero; proving weak mixing requires excluding nonzero time eigenvalues $U_t f = e^{i\lambda t}f$ ($\lambda \ne 0$), which lies beyond the invariant-space analysis treated here (compare~\cite{cf26,oai26b}).

{\begingroup\raggedright
\endgroup}
\end{document}